\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry IV: Cubic twists and matrix sizes},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\IV: Cubic twists and matrix sizes}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
A graph on the torus with $10$ vertices recognizes the algebra of a binary cubic twist whose associator has radical of codimension $3$. We determine the smallest separating graph in each genus and the algebra of all graph evaluations. The same test recovers the least matrix size of a unitary equivalence from $3$ ranks. For sums of ternary volumes with arbitrary radical pairings, the admissible sizes are the multiples of a power of $2$. If the radical has positive dimension, every such size occurs irreducibly.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{2.1pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Can a single graph drawn on a torus distinguish nonisomorphic algebras? If so, how small can we make it? We will see an example where $10$ vertices are necessary and sufficient. Adding a second handle gives a different graph on $10$ vertices. Adding more handles makes the problem harder.

Take a connected trivalent graph $D$ with a cyclic order at each vertex. Thicken the edges into ribbons and cap the boundary circles to obtain a closed surface of genus $g$.

For a finite Moufang loop, label the ends of each edge by inverse elements and require $(xy)z=1$ at every vertex, in cyclic order.

Recall that a loop has a unit and each row and column of its table is a permutation. We use the code loops of Griess~\cite{Griess}, which satisfy the Moufang identity~\cite{Moufang}
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. Their multiplication amounts to adding binary vectors and choosing a sign.

More precisely, take $V=\mathbb F_2^n$ and $f:V\times V\to\mathbb F_2$ with $f(0,a)=f(a,0)=0$. In the complex algebra $E_f$ with orthonormal basis $(e_a)_{a\in V}$ we put
$$e_a e_c=(-1)^{f(a,c)}e_{a+c},\qquad (e_a e_c)e_t=(-1)^{A(a,c,t)}e_a(e_c e_t)$$
where we assume that $A$ is alternating and trilinear. The radical $K=\{a:A(a,V,V)=0\}$ consists of the grades which associate with all others. The signed basis $L_f=\{\pm e_a:a\in V\}$ is our loop, and $\mathbb C[L_f]\simeq\mathbb C[V]\oplus E_f$ splits into even and odd parts for the central sign.

Write $Z_f(D)$ for the number of labelings by $L_f$. We say that $D$ separates if this integer distinguishes the isomorphism classes of $E_f$. We allow loops and parallel edges.

\begin{samepage}
\begin{theoremA}
Fix $n$ and suppose $\dim(V/K)=3$. The least number of vertices of a separating graph in genus $g$ is
$$
\begin{array}{|c|cccc|}\hline
v_g(n)&n=3,4&n=5&n=6&n\ge7\\ \hline
g=0&\infty&\infty&\infty&\infty\\
g=1&2&6&8&10\\
g\ge2&4g-2&4g&4g&4g+2\\ \hline
\end{array}
$$
In particular there is a fixed toroidal graph $D_{10}$ on $10$ vertices with
$$Z_f(D_{10})=Z_{f'}(D_{10})\quad\Longleftrightarrow\quad E_f\simeq E_{f'}\quad\Longleftrightarrow\quad\mathbb C[L_f]\simeq\mathbb C[L_{f'}]$$
as abstract complex algebras. There are $2$ classes at $n=3$ and $3n-8$ for $n\ge4$.
\end{theoremA}
\end{samepage}

There is another way to spend the same $10$ vertices. Make a ring $R_j$ out of $j$ pairs of vertices. Join the members $p_i,q_i$ of a pair by $2$ edges $b_i,c_i$, and join $q_i$ to $p_{i+1}$ by $a_{i+1}$, with indices taken cyclically.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \j/\xa in {1/0,2/2.95,3/7.6}{
\begin{scope}[xshift=\xa cm]
\pgfmathsetmacro{\last}{2*\j-1}
\draw[thick,urlgreen] (0,0) .. controls (0,-.7) and (\last,-.7) .. (\last,0);
\foreach \i in {1,...,\j}{
\pgfmathtruncatemacro{\xx}{2*\i-2}
\draw[thick,citeblue] (\xx,0) -- (\xx+1,0) (\xx,0) .. controls (\xx,.57) and (\xx+1,.57) .. (\xx+1,0);
\ifnum\i>1 \draw[thick,urlgreen] (\xx-1,0)--(\xx,0); \fi
\fill (\xx,0) circle (1.8pt) (\xx+1,0) circle (1.8pt);
}
\node at (.5*\last,-.85) {$R_{\j}$};
\end{scope}}
\end{tikzpicture}
\end{center}
The drawing shows adjacency. Use cyclic orders $(b_i,a_i,c_i)$ and $(c_i,b_i,a_{i+1})$ at $p_i,q_i$. All $3$ graphs are toroidal. For $n\ge7$, keeping the counts on $R_2,R_3$ separately minimizes both the total number of vertices and the size of the largest test. At $n=6$ we save $2$ vertices by using $R_1,R_2$.

How many independent measurements do all the graphs in a given genus provide? Put $N=2^n$ and let $q$ be the cycle rank. Removing the even part gives the normalized odd evaluation
$$M_D=N^{g-q}\big(2^{1-q}Z_f(D)-N^q\big)$$
as a function of $f$. In radical codimension $3$, every such function is a homogeneous polynomial of degree $g$ in the first $3$ ring evaluations. For $n\ge6$ the dimensions of their linear spans are
$$1,\quad3,\quad5,\quad6,\quad6,\quad\ldots$$
starting with the sphere. In every positive genus, graphs with at most $3$ faces already give the entire span.

What do the counts of $2$ algebras on $D_{10}$ tell us when they differ? A scalar change of basis is then impossible, but $2$ by $2$ matrices can already suffice. For products $\mu,\mu'$ the precise condition on a unitary $U$ with entries in $M_m(\mathbb C)$ is
$$\mu'(U\boxtimes U)=U\mu,\qquad (U\boxtimes U)_{(i,j),(a,c)}=U_{ia}U_{jc}$$
where the order matters. We write $\delta$ for the least such $m$, with $\delta=\infty$ if none exists.

The count $Z_f(D_{10})$ recovers $3$ ranks. To define them we use the twisted group algebras of Albuquerque and Majid~\cite{AM} and the cubic description of Morier-Genoud and Ovsienko~\cite{MO}. Compare $e_a e_c$ with $e_c e_a$ and remove the octonion commutation sign on $V/K$. This gives
$$C(a,c)=f(a,c)+f(c,a),\qquad b(a,c)=C(a,c)+\mathbf 1_{\bar a,\bar c\ {\rm independent}}$$
where the bars denote classes in $V/K$. The form $b$ is alternating bilinear. We put
$$\operatorname{rank}b|_{K\times K}=2r,\quad \operatorname{rank}b|_{K\times V}=2r+s,\quad \operatorname{rank}b=2(r+s+t)$$
and use primes for the second table. The form $A$ is the determinant on $V/K$. Write $\operatorname{Stab}(A)$ for the linear changes of coordinates preserving $A$.

\begin{samepage}
\begin{theoremB}
For $2$ twists in dimension $n$ with $\dim(V/K)=\dim(V/K^\prime)=3$, identify the induced volume forms on the quotients and put $\Delta=\max\{|r-r'|,|r+s-r'-s'|\}$. Define the correction by
$$\eta=\begin{cases}
1 & s=s',\quad t\ne t'\\
1 & \{(s,t),(s',t')\}=\{(0,0),(1,1)\}\\
0 & \text{otherwise}
\end{cases}$$
The least matrix size is
$$\delta=2^{\Delta+\eta},\qquad \log_2\delta=\frac12\min_{\rho\in\operatorname{Stab}(A)} \operatorname{rank}(b+\rho^* b')$$
and a size $m\ge1$ occurs precisely when $2^{\Delta+\eta}\mid m$.
\end{theoremB}
\end{samepage}

For instance, take $n=5$ and $(r,s,t)=(1,0,0)$. We get
$$\delta=\begin{cases}4 & (r',s',t')=(0,1,1)\\ 2 & (r',s',t')=(0,1,0)\end{cases}$$
so changing just the last rank can double the size. We realize the minimum by aligning the forms and using Pauli matrices. The lower bound comes from the matrix summands of the nucleus, the elements which associate with every pair. In the $2$ exceptional cases we also use alternativity and the structure of $4$-dimensional subalgebras.

What if $\dim(V/K)$ is arbitrary? The commutation exponent $C$ is still bilinear on $K\times V$.

\begin{samepage}
\begin{theoremC}
For arbitrary binary cubic sign algebras write $K=\operatorname{rad}A$ and define $2r,2r+s$ as the ranks of $C$ on $K\times K,K\times V$. Use the corresponding primed data for the other algebra. Every solution of finite size $m$ satisfies
$$\dim K=\dim K',\qquad 2^{\max(|r-r'|,|r+s-r'-s'|)}\mid m$$
even if the associators are inequivalent.
\end{theoremC}
\end{samepage}

When $s=s'$ and $m=2^{|r-r'|}$ we obtain a further restriction on the corners of the $2$ algebras. The rank formula extends to a sum of volume forms on any number of blocks.

Call a solution irreducible if its entries generate the whole matrix algebra. Which sizes can occur this way?

\begin{samepage}
\begin{theoremD}
Suppose $A$ is a sum of $b\ge1$ volume forms on disjoint $3$-dimensional blocks modulo $K$. If $K\ne0$, the irreducible sizes for any $2$ twists with associator $A$ are exactly
$$\delta,\quad 2\delta,\quad3\delta,\quad\ldots,\qquad \delta=2^{\frac12\min_{\rho\in\operatorname{Stab}(A)}\operatorname{rank}(C+\rho^*C')}$$
even when the pairings of $K$ with the blocks differ. If $K=0$, the irreducible sizes are bounded powers of $2$.
\end{theoremD}
\end{samepage}

The paper is organized as follows. Sections 1-2 introduce the matrix distance and the ranks. Sections 3-4 classify the algebras by torus tests. Sections 5-6 give the smallest tests and the algebra of graph evaluations. Sections 7-9 determine the minimum size for one volume and give obstructions for arbitrary associators. Sections 10-11 treat several blocks and irreducibility. Section 12 gives the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Cubic twists and the matrix distance}

Let $V=\mathbb F_2^n$ and $f:V\times V\to\mathbb F_2$ with $f(0,x)=f(x,0)=0$. Write $E_f$ for the complex algebra with orthonormal basis $(e_x)_{x\in V}$ and multiplication $e_xe_y=(-1)^{f(x,y)}e_{x+y}$. Reassociating 3 basis vectors changes the sign by the exponent
$$A(x,y,z)=f(x,y)+f(x+y,z)+f(y,z)+f(x,y+z)$$
which we assume to be alternating and trilinear. We call $C(x,y)=f(x,y)+f(y,x)$ the commutation exponent. For the description of code loops by cubic forms and their polars, see Hsu~\cite{Hsu} and Vojt\v echovsk\'y~\cite{VC}.

In the notation above, $P(a)=f(a,a)$ has second polar $C$ and third polar $A$. More explicitly,
$$C(a,c)=P(a+c)+P(a)+P(c),\qquad A(a,c,z)=C(a+c,z)+C(a,z)+C(c,z)$$
for all $a,c,z\in V$. Indeed restriction to any plane gives an associative central extension, so squaring a product gives the first identity. Expanding the second right-hand side gives the sum of the $3$ permutations $A(a,c,z),A(z,a,c),A(a,z,c)$, which is $A(a,c,z)$ in characteristic $2$. These facts also show that equal associators yield an alternating bilinear difference of commutators. O'Brien and Vojt\v echovsk\'y~\cite{OV} classify code loops through dimension $8$ by analyzing the orbits of these data. Here our equivalence allows a change of basis over $\mathbb C$.

Given 2 such algebras $E,E'$ with products $\mu,\mu'$, a solution of size $m$ is a unitary matrix $U$ with entries in $M_m(\mathbb C)$ such that
$$\mu'(U\boxtimes U)=U\mu,\qquad (U\boxtimes U)_{(i,j),(a,c)}=U_{ia}U_{jc}$$
in the indicated order of multiplication. Write $\delta(E,E')$ for the least size and set $\delta(E,E')=\infty$ when no finite size is possible. For the related distinction between ordinary and quantum isomorphism of graphs, see Atserias et al.~\cite{At} and Musto, Reutter and Verdon~\cite{MRV}. Here the tensor to be preserved is a multiplication, and we keep track of the coefficient size $m$.

Write $E$ for the first complex sign algebra and $E'$ for the second. A solution with entries in $M_m(\mathbb C)$ gives a multiplicative linear map $\Phi:E\to E'\otimes M_m(\mathbb C)$ by reading each column as the image of its basis vector. It preserves the unit, since left multiplication by $\Phi(1)$ fixes every column of the unitary and therefore gives the identity after right cancellation.

The reverse comparison is available at the same size. In a signed basis the cap $1^*m_E$ is a real diagonal matrix $B$ of signs, where $1^*$ denotes the adjoint of the unit map. Since $U$ fixes the unit, multiplicativity gives
$$U^tB'U=B,\qquad (U_{ia}^*)_{ia}=B'UB$$
where the second identity uses $B^2=(B')^2=1$ and unitarity. Thus the entrywise adjoint matrix is unitary and $U^*$ is unitary over the opposite coefficient algebra as well. Multiplying the original intertwining equation by the inverses gives the reverse equation over that opposite algebra, because taking the adjoint of the ordered tensor square reverses coefficient order. Transpose identifies $M_m^{\rm opp}$ with $M_m$.

One more observation concerns phases. When 2 factors have the same associator and commutation exponents, the ratio of their signs is a symmetric cocycle. Its central extension by the circle is abelian. Lift a basis of $V$ and multiply each lift by a phase making its square $1$. The commuting lifts give a section. Thus the products are identified by a unitary diagonal change of basis.

\begin{samepage}
\begin{proposition}\label{rmetric}
On scalar unitary isomorphism classes of a fixed Hilbert dimension, $\log_2\delta$ is an extended metric. For a common associator $A$ we have
$$\log_2\delta(E_f,E_{f'})\le \frac12\min_{\rho\in\operatorname{Stab}(A)} \operatorname{rank}(C+\rho^* C')$$
where the minimum is over linear changes of grades preserving $A$.
\end{proposition}
\end{samepage}

\begin{proof}
Scalar unitary changes of basis transport solutions. The reverse comparison just proved gives symmetry. $2$ solutions of sizes $m,l$ compose in separate tensor legs in $M_m\otimes M_l$. The coefficients in the $2$ legs commute, so the $2$ ordered product relations give the product relation for the composite. Taking minimal sizes gives
$$\delta_{13}\le\delta_{12}\delta_{23},\qquad \log_2\delta_{13}\le\log_2\delta_{12}+\log_2\delta_{23}$$
and size $1$ means precisely a scalar unitary isomorphism.

For the inequality relabel the second factor by $\rho$. A difference in commutation exponents of rank $2j$ always gives a size-$2^j$ solution. Choose symplectic coordinates for that difference and take, for each hyperbolic plane, the standard $2$ anticommuting Pauli matrices with square one, as in the binary description of Dehaene and De Moor~\cite{DD}. Products in fixed order on the $j$ tensor factors give unitaries indexed by the grades with exactly the required commutation signs. Their multiplication cocycle differs from the ratio of the $2$ sign tables by a symmetric cocycle. After adjusting phases as above, the grade matrices $R_a\in M_{2^j}$ satisfy
$$R_aR_c=(-1)^{f(a,c)+f'(\rho a,\rho c)}R_{a+c}$$
so $e_a\to e'_{\rho a}\otimes R_a$ intertwines the products.
\end{proof}

Can we cancel the twists before we choose a particular matrix solution? In the associative case, twisting the group algebra changes its quantum automorphism group by a cocycle twist~\cite{BBC}. Brannan, Elzinga, Harris and Yamashita~\cite{BEHY} compare quantum automorphism groups of finite-dimensional $C^*$-algebras using matrix amplifications and crossed products. For a single product the universal coefficient algebra below is a unitary analogue of the Manin-Tambara coacting bialgebra. Agore, Gordienko and Vercruysse~\cite{AGV} treat universal coactions for general operations. Here we can twist the $2$ products independently.

\begin{samepage}
\begin{proposition}[A two-sided model]\label{rmodel}
Fix any sign product $E$ graded by $V$ with the basis above. Let $x$ be the universal unitary over the coefficient algebra $\mathcal U$ preserving its multiplication. For normalized circle-valued $2$-cocycles $p,q$, twist the products at source and target, respectively. Their universal solution has coefficient algebra
$$C^*(x_{ia}\otimes\lambda_i^{\bar q}\otimes\lambda_a^p:i,a\in V) \ \subset\mathcal U\otimes M_{\#V}\otimes M_{\#V}$$
where $\lambda_a^p e_c=p(a,c)e_{a+c}$.
\end{proposition}
\end{samepage}

\begin{proof}
The identity solves the original problem and all coefficients of a unitary are contractions. The supremum of representation norms on the polynomial relations is finite on each polynomial, so completion modulo the null ideal gives $\mathcal U$. The construction works for arbitrary $\mathcal U$. Indeed the displayed matrix is obtained by multiplying $x$ by diagonal unitaries on its $2$ sides. The $2$ multiplications
$$\lambda_i^{\bar q}\lambda_j^{\bar q}=\overline{q(i,j)}\lambda_{i+j}^{\bar q},\qquad \lambda_a^p\lambda_c^p=p(a,c)\lambda_{a+c}^p$$
give the required twisted relation. Conversely, for a solution $U$, the matrix with entries $U_{ia}\otimes\lambda_i^q\otimes\lambda_a^{\bar p}$ preserves the original product by the inverse cancellation. Apply the resulting representation of $\mathcal U$ to the displayed generators. Each regular factor now occurs together with its complex conjugate. For a unitary $R$ we have
$$(R\otimes\bar R)\xi=\xi,\qquad \xi=\frac{1}{\sqrt{\#V}}\sum_t e_t\otimes e_t$$
and the adjoint fixes $\xi$ as well. Compression to these $2$ lines is multiplicative on the generated algebra, since their tensor product reduces every generator. It sends the displayed generators to $U_{ia}$. This proves universality.
\end{proof}

\section{The 3 ranks}

Put $K=\operatorname{rad} A=\{x:A(x,V,V)=0\}$. Suppose $\dim(V/K)=3$, so that the alternating form on $V/K$ is the volume form. We allow all pairings between $K$ and a complementary space.

Write $V=K\oplus L$, where $K$ is the radical of the associator, $k=\dim K$ and $L=\mathbb F_2^3$. The associator exponent $A$ is the determinant on $L$. Write $C$ for the commutation exponent of the given sign algebra and $C_{\mathbb O}$ for the pullback from $L$ of the ordinary octonion exponent, from the twisted product described by Basak~\cite{Basak}. The latter is one exactly on independent pairs in $L$. Thus $b=C+C_{\mathbb O}$ is alternating bilinear, since the $2$ exponents have the same third polar. Every linear map preserving the associator preserves $C_{\mathbb O}$. Use the parameters
$$2r=\operatorname{rank} b|_{K\times K},\qquad 2r+s=\operatorname{rank} b|_{K\times V},\qquad 2(r+s+t)=\operatorname{rank} b$$
where the middle rank is the dimension of the image of $K$ in $V^*$. The admissible triples have $2r+s\le k$, $0\le s\le 3$ and $0\le 2t\le 3-s$, with $r,s,t$ integers and $r\ge0$.

Indeed, split a symplectic part $W$ of dimension $2r$ from $K$, write $K=W\oplus H$ for the resulting decomposition and lift $L$ orthogonally to $W$. The pairing of $H$ with $L$ has rank $s$. Choose bases so that its nonzero part consists of $s$ matching pairs. Eliminating these $s$ pairs gives
$$L_0=\ker(L\to H^*),\qquad \dim L_0=3-s,\qquad \operatorname{rank}b|_{L_0\times L_0}=2t$$
where $L\to H^*$ is the pairing map. A shear $u\to u+g(u)$ with $g:L\to H$ allows arbitrary changes of the form on $L$ vanishing on $L_0\times L_0$. In fact each such change is a sum of wedges $\ell\wedge\ell'$ with $\ell$ in the annihilator of $L_0$, and one can use $g(u)=\ell'(u)z$ with $b(z,-)|_L=\ell$. All basis changes on $L$ preserve its volume. The triples therefore classify the alternating differences up to the stabilizer of the associator.

The phase adjustment of Section 1 shows that these reductions preserve all admissible sizes. To use the ranks for scalar recognition, we need to see them in an algebra whose grading has been forgotten.

Write $h=\dim H=k-2r$, $\beta=b|_{H\times L}$ and $H_0=\{z\in H:\beta(z,L)=0\}$. In the decomposition $V=W\oplus H\oplus L$ the commutation exponent reads
$$C(w+z+u,w'+z'+v)=C(w,w')+\beta(z,v)+\beta(z',u)+C(u,v)$$
for $w,w'\in W$, $z,z'\in H$ and $u,v\in L$. Indeed $C$ agrees with $b$ as soon as one variable lies in $K$, and $C_{\mathbb O}$ is pulled back from $L$. In particular $L_0$ and $H_0$ are the right and left kernels of $\beta$ and have dimensions $3-s$ and $h-s$.

The $3$ ranks classify the forms modulo a linear change of coordinates, at the level of $C$. A linear summand in the square map $P$ disappears under polarization. The corresponding change of $f$ can therefore be absorbed by complex phases, even when it changes the square of a loop element.

\section{Trace tests on the torus}\label{sec:radical}

For the binary factor $f$ put $N=2^n$ and write $L_f$ for the code loop on $\mathbb F_2\times V$ with product $(s,x)(t,y)=(s+t+f(x,y),x+y)$. The half-sums and half-differences of the basis elements at each grade split its complex algebra into the even algebra $\mathbb C[V]$ and the odd algebra $E_f$. At each vertex of a trivalent graph in cyclic order we evaluate $B(xy,z)$, where $B(x,y)$ is the identity coefficient in $xy$. On each edge we use the inverse pairing. Write $Z_f(D)$ for the resulting scalar on a connected diagram $D$. For comparison, Mulase and Yu~\cite{MulaseYu} evaluate ribbon graphs on finite group algebras, and Turaev~\cite{Tur} expresses the corresponding surface invariants for cocycles in terms of projective representations. Here the phase also depends on the associator.

A flow assigns a grade to every edge with zero sum around each vertex. Write $\tau_f(x,y,z)=f(x,y)+P(z)$ on such triples. Let $\Phi_f$ be the sum of $\tau_f$ at the vertices and $P$ on the edges, and let $W_f(D)$ be the sum of $(-1)^{\Phi_f}$ over all flows. We have
$$Z_f(D)=2^{q-1}\left(N^q+W_f(D)\right)$$
where $q$ is the cycle rank of $D$. Indeed the signs at the ends of an edge differ by $P$ of its grade. Choosing one sign per edge leaves the incidence equations at the vertices, with the single consistency condition $\Phi_f=0$. Each consistent flow has $2^q$ lifts, and there are $N^q$ flows in all.

For $j\geq 1$ let $R_j$ have vertices $p_i,q_i$ indexed by $i\in \mathbb Z_j$. Its ordered slots are
$$p_i=(b_i,a_i,c_i),\qquad q_i=(c_i,b_i,a_{i+1})$$
where equal edge names are paired. In particular $R_1$ is a theta graph up to cyclic rotation of the slots. These diagrams all have genus one. In fact, crossing an edge and taking the next slot in cyclic order gives the face cycles indexed by $i$
$$(p_i,b_i),\ (q_i,a_{i+1}),\ (p_{i+1},c_{i+1}),\ (q_{i+1},b_{i+1}),\ (p_{i+1},a_{i+1}),\ (q_i,c_i)$$
which exhaust the $6j$ half-edges, so the Euler characteristic is $2j-3j+j=0$. Define
$$t_j=(2N)^{-j}Z_f(R_j)-N$$
where the subtraction removes the contribution of the even algebra.

\begin{samepage}
\begin{proposition}\label{prop:ring}
On the full loop algebra, let $(u_i)$ and $(u^i)$ be dual bases for the canonical bilinear form given by the coefficient of the identity in the product. The operator
$$F(x)=\frac{1}{2N}\sum_i (u_i x)u^i$$
is intrinsic. On the even sector it is the identity. On the odd sector its homogeneous eigenvalues are
$$\lambda_a=\frac{1}{N}\sum_{b\in V}(-1)^{C(a,b)}$$
and the traces satisfy
$$t_j=\operatorname{Tr}(F^j)-N=\sum_{a\in V}\lambda_a^j =N^{-j} W_f(R_j)$$
for every $j\ge1$.
\end{proposition}
\end{samepage}

\begin{proof}
The identity coefficient of $x$ is $\operatorname{Tr}(M_x)/(2N)$, as left multiplication by a nonidentity loop element fixes no basis element. Hence both the form and its inverse tensor $\sum_i u_i\otimes u^i$ are intrinsic. In the loop basis the dual of $y$ is $y^{-1}$. By diassociativity, $(yx)y^{-1}$ is $x$ multiplied by the central sign with exponent $C(a,b)$ when $x,y$ have grades $a,b$. The central sign acts by $+1$ and $-1$ on the $2$ sectors, respectively. Each grade $b$ has $2$ lifts, giving the stated eigenvalues.

In the contraction for $R_j$, the edge $c_i$ feeds the product of the first $2$ inputs at $p_i$ into the first input at $q_i$. The edge $b_i$ inserts the inverse tensor, so the $2$ vertices together implement $2N F$. Closing the $a_i$ edges takes the trace. Since $R_j$ has cycle rank $j+1$, we obtain
$$(2N)^j\operatorname{Tr}(F^j)=Z_f(R_j)=2^j(N^{j+1}+W_f(R_j))$$
by the operator and flow expansions respectively. This yields both normalizations.
\end{proof}

For each $a$ let $d_a^{\rm nc}$ count the grades $b$ with $C(a,b)=1$. In the sum of Proposition~\ref{prop:ring}, exactly $d_a^{\rm nc}$ terms have sign $-1$ and the remaining $N-d_a^{\rm nc}$ have sign $+1$. Thus $\lambda_a=(N-2d_a^{\rm nc})/N$. For example, in the octonion case $n=3$ each nonzero grade anticommutes with the $6$ grades outside its line. Thus
$$\lambda_0=1,\qquad \lambda_a=-\frac12\quad(a\ne0),\qquad t_j=1+7\left(-\frac12\right)^j$$
The first $2$ rings give $t_1=-5/2$ and $t_2=11/4$. We seek a separating pair of toroidal contractions valid in every dimension.

Return to the decomposition in Section 2. Only grades in $H\oplus L_0$ can give nonzero eigenvalues of the odd sector.

\begin{samepage}
\begin{lemma}\label{lem:radical-spectrum}
Put $m=2^{h-s}$ and $\ell=(8-2^s)m$. The odd sector has $m$ eigenvalues equal to $1$, $\ell$ of absolute value $1/2$, and all others zero. Consequently
$$
\begin{aligned}
 t_1&=\frac{2^h}{8}\sum_{u,v\in L_0}(-1)^{C(u,v)},\\
t_2&=m+\ell/4,\qquad t_4=m+\ell/16=(24-2^s)2^{h-s}/16
\end{aligned}
$$
where $L_0$ is the kernel on the quotient side.
\end{lemma}
\end{samepage}

\begin{proof}
In the average for $\lambda_{w+z+u}$, summation over $w'$ and $z'$ forces $w=0$ and $u\in L_0$ by character orthogonality. For $u=0$, the remaining average equals the indicator of $z\in H_0$.

For a nonzero $u\in L_0$ it is the normalized sign sum on $L$ of
$$q(v)=\beta(z,v)+C(u,v)$$
where the quadratic function $q$ has polar $A(u,-,-)$ of rank $2$ with radical $\langle u\rangle$, and $q(u)=0$. Indeed, squaring the normalized sum and substituting $v'=v+d$ gives
$$\frac{1}{8}\sum_{d\in L}(-1)^{q(d)} \left(\frac{1}{8}\sum_{v\in L}(-1)^{A(u,v,d)}\right) =\frac{2}{8}$$
since precisely the $2$ vectors in $\langle u\rangle$ contribute to the outer sum. There are $2^h(2^{3-s}-1)=\ell$ such pairs $(z,u)$. Summing the remaining averages over $z\in H$ forces $v\in L_0$, proving the first trace formula. The even powers follow immediately.
\end{proof}

The first trace distinguishes the residual choices of the commutation exponent. Here is a direct description on $L_0$.

\begin{samepage}
\begin{lemma}\label{lem:radical-orbits}
For fixed $n,r,s$, the last column of the following table separates the linear equivalence classes of $C$.
$$
\begin{array}{|c|clr|}\hline
s & \dim L_0 & \text{type on }L_0 &
     \displaystyle\sum_{u,v\in L_0}(-1)^{C(u,v)}\\ \hline
 0&3&P|_{L_0}=\mathbf 1_{u\ne0}&-20\\
 0&3&P|_{L_0}=\mathbf 1_{u=p},\quad p\ne0&28\\
 1&2&C|_{L_0\times L_0}=0&16\\
 1&2&C|_{L_0\times L_0}\text{ nondegenerate}&4\\
 2&1&C|_{L_0\times L_0}=0&4\\
3&0&C|_{L_0\times L_0}=0&1\\ \hline
\end{array}
$$
Here $P|_{L_0}$ is taken modulo linear forms in the first $2$ rows.
\end{lemma}
\end{samepage}

\begin{proof}
Symplectic bases identify the $W$ blocks. Bases for $H,L$ put $\beta$ in rank normal form, leaving arbitrary changes of basis on $L_0$ available. All invertible maps on $L$ preserve its volume form over $\mathbb F_2$. Thus, after identifying the restrictions on $L_0$, the difference of the $2$ functions on $L\times L$ is alternating bilinear by the polar identity and vanishes on $L_0\times L_0$.

Replacing the lift $u$ by $u+g(u)$, with $g:L\to H$ linear, changes the restriction by
$$C(u+g(u),v+g(v))+C(u,v)=\beta(g(u),v)+\beta(g(v),u)$$
on $L\times L$, preserving the other blocks. Every such difference is obtained this way. In a basis beginning with a basis of $L_0$, take the strict upper triangular part of its matrix. Its first $\dim L_0$ columns vanish, so each row belongs to the image of $H\to L^*$, which is the annihilator of $L_0$. Lift the rows to define $g$ on the basis. Adding the transpose recovers the difference. This proves sufficiency of the restricted data.

For $s=0$ the coefficient of the cubic monomial in $3$ binary coordinates is one. Modulo linear forms there are consequently $8$ possibilities, given by the $3$ quadratic coefficients. The $8$ indicators in the table all have odd weight, hence cubic coefficient one by summing their multilinear expansions over $L$. They are distinct modulo linear forms since pairwise differences have weight $2$ or $6$, while a nonzero linear form has weight $4$. The $7$ singleton indicators are permuted transitively. For $\mathbf 1_{u\ne0}$ precisely the $7\cdot 6$ independent ordered pairs have polar one. For $\mathbf 1_{u=p}$ these are the independent pairs having $p$ among $u,v,u+v$, of which there are $3\cdot6$. Thus we obtain
$$8^2-2\cdot7\cdot6=-20,\qquad 8^2-2\cdot3\cdot6=28$$
for the first $2$ sums. For $s>0$ the volume form vanishes on $L_0$, so the restricted polar is alternating bilinear. In dimension $2$ its ranks are zero and $2$, and in smaller dimensions only zero occurs. Character orthogonality gives each remaining sum as $\#L_0$ times the size of the restricted radical.
\end{proof}

\begin{samepage}
\begin{theorem}\label{thm:radical}
For fixed $n$ and $\dim(V/K)=3$, the $2$ binary sign extensions satisfy
$$\mathbb C[L_f]\simeq\mathbb C[L_{f'}]\quad\Longleftrightarrow\quad(t_1,t_4)=(t'_1,t'_4)\quad\Longleftrightarrow\quad C=\rho^*C'\ \text{ for some }\rho\in GL(V)$$
where the isomorphism is one of abstract algebras. Equivalently $P=P'\circ\rho+\ell$ for some $\rho\in GL(V)$ and $\ell\in V^*$. Thus $2$ connected toroidal diagrams with $2$ and $8$ vertices suffice uniformly in $n$.
\end{theorem}
\end{samepage}

\begin{proof}
Proposition~\ref{prop:ring} gives the implication from isomorphism to equal traces. The $3$ traces admit the direct inversion
$$m=\frac{4t_4-t_2}{3},\qquad \ell=\frac{16(t_2-t_4)}{3}$$
but in fact we can omit $t_2$. By the even trace formulas, the odd part of the positive integer $16t_4$ is respectively $23,11,5,1$ for $s=0,1,2,3$. This recovers $s$, then $h$ from the same equation and $r$ from $n$. The first trace formula and Lemma~\ref{lem:radical-orbits} recover the class of $C$. Equality of the polars after a coordinate change says exactly that the resulting difference of square maps is additive, hence linear. The diagonal phase adjustment of Section 1 identifies the odd products and extends by the identity on the even part.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:radical-recognition}
Suppose $\dim(V/K)=3$ for the first factor and take an arbitrary binary factor in the same dimension for the second. Then
$$\mathbb C[L_f]\simeq\mathbb C[L_{f'}]\quad\Longleftrightarrow\quad E_f\simeq E_{f'}\quad\Longleftrightarrow\quad Z_f(D)=Z_{f'}(D)\ \text{ for all }D\in\{K_4,R_1,R_4\}$$
where the algebras are ungraded, $K_4$ is spherical and $R_1,R_4$ are toroidal.
\end{corollary}
\end{samepage}

\begin{proof}
For a general factor write $d=\dim(V/K)$. Give the $4$ faces of the spherical tetrahedron potentials $0,x,y,z$, and label each edge by the sum of the adjacent potentials. This parametrizes all flows, since these $N^3$ assignments are distinct and the cycle rank is $3$. For any cyclically ordered triple of incident potentials $a,b,c$ set $u=a+b$, $v=b+c$, $w=c+a$ and $H(a,b)=f(a,a+b)$. Then
$$H(a,b)+H(b,a)=P(u),\qquad \tau_f(u,v,w)=A(a,b,c)+H(a,b)+H(b,c)+H(c,a)$$
where the first identity uses $A(a,u,u)=0$. The second follows by expanding $A(a,u,v)=A(a,b,c)$ and using the first identity on $w$. The $2$ traversals of an edge are opposite, so their $H$ terms cancel its $P$ term in the flow exponent. Just the vertex opposite the zero face contributes, giving $A(x,y,z)$. Summing its sign over $z$ leaves $N$ for $y$ in the radical of $A(x,-,-)$ and zero otherwise. Thus
$$\frac{W_f(K_4)}{N^3} =\frac{1}{N}\sum_{x\in V}2^{-\operatorname{rank} A(x,-,-)} \leq 2^{-d}+\frac{1-2^{-d}}{4}$$
since every nonzero alternating bilinear form has rank at least $2$. If $d=0$ the left side is one. Otherwise $d\geq3$, since $A$ descends to a nonzero alternating trilinear form on $V/K$. When $d=3$ every nonzero contraction has rank $2$ and the ratio is $11/32$. For $d>3$ the bound is strictly smaller. Hence the tetrahedron recognizes this stratum by the flow formula. Theorem~\ref{thm:radical} then applies. The coordinate and phase isomorphism in the proof above preserves the odd summand. Conversely any isomorphism of odd summands extends by identifying the even summands, both copies of $\mathbb C[V]$.
\end{proof}

\section{One graph and the number of classes}

For a diagram $D$ and an edge $e$, cut $e$ in its interior. Cut an edge of a disjoint spherical tetrahedron in the same way. Splice the $2$ pairs of ends crosswise between the components, retaining all cyclic orders. We call this operation insertion of a tetrahedron on $e$. It preserves the genus. Indeed, remove a small disk around each cut point and glue the boundary circles by an orientation-reversing map matching the ends. The surface is the connected sum with a sphere. The $2$ distinct faces incident with the cut tetrahedral edge each attach to a face of $D$ along a boundary interval. The resulting faces are still disks, even if both intervals belong to the same face of $D$.

Let $D_*$ be obtained from $R_1$ by inserting one tetrahedron on the $a_1$ edge and $2$ in series on the $b_1$ edge. For the second insertion on this last edge, use the new segment incident with $p_1$. The diagram is connected, has $14$ vertices and has genus one.

\begin{samepage}
\begin{theorem}
Fix $n$ and assume $\dim(V/K)=3$ for both factors. Then
$$Z_f(D_*)=Z_{f'}(D_*)\quad\Longleftrightarrow\quad\mathbb C[L_f]\simeq\mathbb C[L_{f'}]$$
so this one graph detects the conditions of Theorem~\ref{thm:radical}. Without the codimension assumption on the second factor, $Z_f(K_4)$ and $Z_f(D_*)$ together suffice.
\end{theorem}
\end{samepage}

\begin{proof}
Write $w(a)=2^{-\operatorname{rank}A(a,-,-)}$. On the $2$ edges connecting an inserted tetrahedron to the rest of the graph the grades coincide, by summing the vertex equations over the inserted component. Flows are therefore pairs of flows on the $2$ original diagrams with equal grades on the cut edges. The phases add, since the $2$ removed edges and the $2$ new ones all have that same grade, and the vertex terms are unchanged. With grade $a$ fixed on the cut tetrahedral edge, set the potentials of the $2$ adjacent faces to $0,a$. By the tetrahedron calculation in Section~\ref{sec:radical}, the other $2$ potentials $x,y$ are free and the signed sum of this component is
$$\sum_{x,y\in V}(-1)^{A(a,x,y)}=N^2w(a)$$
by character orthogonality. On $R_1$ the vertex terms cancel by cyclic symmetry and the edge terms sum to $C(a,b)$. Successive insertions give
$$\frac{W_f(D_*)}{N^7} =\frac{1}{N}\sum_{a,b\in V}(-1)^{C(a,b)}w(a)w(b)^2 =\frac{2^h}{8}\sum_{u,v\in L_0}(-1)^{C(u,v)}w(u)w(v)^2$$
where the last equality uses the block decomposition as in the proof of Lemma~\ref{lem:radical-spectrum}, since $w$ is constant on cosets of $K$.

On $L$ the weight is one at zero and $1/4$ elsewhere. Put $d_0=\#L_0$ and $S=\sum_{u,v\in L_0}(-1)^{C(u,v)}$. Separating the zero row and column gives
$$\frac{512\,W_f(D_*)}{N^7} =2^h\bigl(64+20(d_0-1)+S-2d_0+1\bigr) =2^h(45+18d_0+S)$$
where $S$ includes all $2d_0-1$ terms on the zero row or column. In the order of the rows in Lemma~\ref{lem:radical-orbits} the $6$ coefficients of $2^h$ are
$$169,\quad217,\quad133,\quad121,\quad85,\quad64$$
with pairwise distinct odd parts. The flow formula thus recovers the row, then $h$, and hence $r$. This proves the first claim. Corollary~\ref{cor:radical-recognition} supplies the test of the codimension using $K_4$ alone.
\end{proof}

\begin{samepage}
\begin{remark}
There is also a $12$-vertex test of genus $2$ in the same stratum. Subdivide one edge in each of $R_1,R_4$ and join the new vertices by a bridge, giving a diagram $D'$. The bridge joins $2$ ribbon surfaces along boundary intervals, merging $2$ faces, so the genera add. Its grade is zero by the vertex equations on either side. For a subdivided edge of grade $a$ the new vertex contributes $\tau_f(a,a,0)=P(a)$, canceling the extra edge term. Consequently
$$W_f(D')=W_f(R_1)W_f(R_4)=N^5 t_1t_4$$
and the first and fourth trace formulas give $128t_1t_4=2^{2h-s}S(24-2^s)$. In table order its signed odd parts are $-115$, $161$, $11$, $11$, $5$ and $1$. The $2$ rows giving $11$ have $s=1$ and their values at fixed $h$ differ by a factor of $4$. Since $h=n-3\ (2)$, changing $h$ can only multiply the value in a given row by a power of $16$. Thus $D'$ also separates the rows and recovers $h$.
\end{remark}
\end{samepage}

\medskip
\noindent\textit{A 10-vertex separating diagram.} The next test uses a smaller graph and a direct calculation of its phase. Label $15$ edges by $0,\ldots,14$. Define $D_{10}$ by the cyclic triples
$$
\begin{array}{|ccccc|}\hline
(0,13,4)&(2,8,12)&(13,3,2)&(12,10,9)&(8,9,1)\\
(1,11,6)&(5,6,3)&(5,14,10)&(4,11,7)&(7,14,0)\\ \hline
\end{array}
$$
where we identify slots with the same edge label. This simple graph is connected. Crossing an edge and taking the next slot gives $5$ faces of lengths $3,5,10,6,6$. Thus its genus is one.

\begin{samepage}
\begin{proposition}\label{prop:torus-ten}
For fixed $n$ and $\dim(V/K)=3$, the single value $Z_f(D_{10})$ separates the classes in Theorem~\ref{thm:radical}. In the row order of Lemma~\ref{lem:radical-orbits}, the $6$ possible formulas are given by
$$\frac{512\,W_f(D_{10})}{N^5} = 2^h\,c_i,\qquad (c_1,\ldots,c_6)=(232,328,160,136,64,22)$$
where $i$ indexes the row. If only one factor is known to have this radical codimension, add the spherical tetrahedron as in Corollary~\ref{cor:radical-recognition}.
\end{proposition}
\end{samepage}

\begin{proof}
Use $6$ independent variables $x,y,z,u,m,t\in V$. In the following array a string is the sum of its letters. The entry in column $i$ and row $j$ gives the grade on edge $j+i$.
$$
\begin{array}{|c|ccccc|}\hline
j\backslash i &0&1&2&3&4\\ \hline
 0&yzut&xyumt&x&xm&yzumt\\
 5&yum&xyu&yzu&xu&ymt\\
10&yumt&mt&u&m&t\\ \hline
\end{array}
$$
The $3$ grades at each vertex sum to zero. The $6$ variables can be recovered from edges $2,12,13,14,5,7$ in that order, recovering $x,u,m,t,y,z$ respectively. Since the cycle rank is $6$, this gives all the flows.

We claim that the phase is
$$\Phi_f=C(x,y)+A(x,y,t)+A(x,u,m)+A(z,m,t)$$
in these coordinates. To check it, take a factor linear in its second entry. Such a representative can be constructed term by term from the square map. For linear and quadratic monomials take the bilinear factors $a_i b_i$ and $a_i b_j$. For a cubic monomial on $i,j,k$ take $a_i a_j b_k+a_j a_k b_i+a_k a_i b_j$. Its coboundary is the alternating determinant on those coordinates. The resulting factor has the prescribed square and third polar. Its difference from the original factor is a symmetric cocycle with zero diagonal. Its extension is an elementary abelian group and splits by lifting a basis, so it is a coboundary and the phase is unchanged.

For this representative, $f(a+b,c)=f(a,c)+f(b,c)+A(a,b,c)$. Here is an explicit tally for the substitution. Make a list of pairs of strings $(I,J)$ by taking $(I_a,I_b)$ and $(I_c,I_c)$ at every triple $(a,b,c)$ above, and $(I_e,I_e)$ once for each edge $e$, where $I_e$ is the displayed string. For each pair the expansion is
$$\sum_{i\in I,\ j\in J}f(i,j) +\sum_{\{i,k\}\subset I,\ j\in J} A(i,k,j)$$
where each unordered pair $\{i,k\}$ is counted once. Modulo $2$, only $(x,y)$ and $(y,x)$ survive in the first sum. The surviving triples in the second are $\{x,y,t\}$, $\{x,u,m\}$ and $\{z,m,t\}$. This proves the phase identity above.

Write $\bar a$ for the image in $V/K$. Averaging the phase sign over $z,u$ forces $\bar m,\bar t$ to be dependent and $\bar x,\bar m$ to be dependent. This follows from character orthogonality and the volume form on the quotient. Averaging also over $m,t$ therefore gives $(-1)^{C(x,y)}L(\bar x,\bar y)/64$. The values of $L$ are
$$
\begin{array}{|c|r|}\hline
\text{condition}&L\\\hline
\bar x=0&22\\
\bar x\ne0,\ \bar y\in\langle\bar x\rangle&10\\
\bar x,\bar y\text{ independent}&2\\ \hline
\end{array}
$$
according to the dependence of the 2 grades. Indeed for $\bar m=0$ the sum over $\bar t$ gives $8$ for dependent $\bar x,\bar y$ and zero otherwise. For $\bar m\ne0$, there are $7$ choices if $\bar x=0$, and just $\bar m=\bar x$ otherwise. Each permits $\bar t=0,\bar m$, both with positive sign.

Finally sum over $x,y$ using the block decomposition. As in the first trace formula this leaves the $2$ quotient variables in $L_0$. Write $d_0=\#L_0$ and $S=\sum_{a,b\in L_0}(-1)^{C(a,b)}$. Dependent pairs have zero polar and there are $3d_0-2$ of them. Thus
$$\frac{512\,W_f(D_{10})}{N^5} =2^h\bigl(22d_0+20(d_0-1)+2(S-3d_0+2)\bigr) =2^h(36d_0+2S-16)$$
and the $6$ coefficients have odd parts $29,41,5,17,1,11$. They determine the row and then $h$, proving the assertion.
\end{proof}

\medskip
\noindent\textit{How many refinements give each algebra?}

\begin{samepage}
\begin{corollary}\label{cor:counts}
In radical codimension $3$ there are $2$ isomorphism types at $n=3$ and $3n-8$ for $n\ge4$. More precisely, fix the alternating associator and count square maps modulo addition of linear forms, before changes of coordinates. Write $k=n-3$ and $I(m,j)=\prod_{i=0}^{j-1}(2^m-2^i)$. For fixed $r$, $h=k-2r$ and a row of Lemma~\ref{lem:radical-orbits} with $s\le h$, the multiplicity is
$$\frac{I(k,2r)}{|\operatorname{Sp}(2r,2)|}\, 2^{6r}\, \frac{I(h,s)I(3,s)}{I(s,s)}\,c,\qquad c=1,7,4,4,8,8$$
in the order of the $6$ rows, with empty products and the order of the zero-dimensional symplectic group taken as one.
\end{corollary}
\end{samepage}

\begin{proof}
All such associators are linearly equivalent. For one fixed associator, the possible polars differ freely by alternating bilinear forms. A rank-$2r$ alternating form on $K$ is the pullback of a fixed symplectic form by a surjection to a space of dimension $2r$. $2$ surjections give the same form precisely when they differ by a symplectic automorphism of the target, giving the first factor. Choose a complement $W$ to its radical $H$ and an initial complement $L$ to $K$. The pairing on $W\times L$ is arbitrary, giving $2^{6r}$ choices. The rank-$s$ pairing on $H\times L$ is a rank-$s$ map $H\to L^*$. Factor it through a space of dimension $s$ by a surjection and an injection, up to change of basis in that space. This gives the third factor.

Correcting $L$ by $W$ leaves the pairing with $H$ unchanged and translates the $8$ possibilities on $L$ bijectively. When $s=0$ their counts are one and $7$. When $s=1$ each alternating form on the plane $L_0$ has $4$ extensions. For $s\ge2$ all $8$ give the same restriction. In particular, every allowed row occurs. Theorem~\ref{thm:radical} therefore gives the number of classes as
$$\sum_{h=k,k-2,\ldots\ge0} \left(2+2\mathbf 1_{h\ge1}+\mathbf 1_{h\ge2}+\mathbf 1_{h\ge3}\right)$$
with $h$ decreasing by $2$ from $k$. At $k=0,1,2$ the values are $2,4,7$, and for $k\ge3$ lowering $k$ by $2$ removes $6$. This proves the formula.
\end{proof}

For $n=3,4$ the $5$ and $16$ nonassociative code loops counted by O'Brien and Vojt\v echovsk\'y~\cite{OV} give just $2$ and $4$ complex algebras, respectively. Adding a linear form to $P$ leaves $C$ unchanged, and the phases of Section 1 absorb the change of squares. The program \texttt{counts.py} tabulates the algebra counts.

The torus computation can be checked directly with \texttt{torus10.py}. The pair of traces and the weighted diagram give independent checks of the parameters, using \texttt{cpu1.py} and the recorded calculation of \texttt{gpu.py}.

\section{The smallest separating graphs}\label{sec:small}

Is it possible to improve on $D_{10}$ by adding handles? We keep $\dim(V/K)=3$. A test is a connected trivalent ribbon graph $D$, allowing loops and parallel edges. A test separates if $Z_f(D)$ distinguishes all classes of $E_f$ at fixed $n$. With $v$ vertices, genus $g$ and $l$ faces after capping the boundary circles, put
$$q=1+v/2=2g+l-1,\qquad M_D=N^{g-q}W_f(D)$$
by Euler's formula. For the rings, $M_{R_j}=t_j$. The bridge join of Section 4 adds the cycle ranks and genera, hence multiplies the $M_D$. Its vertex count is the sum of the $2$ counts plus $2$.

\begin{samepage}
\begin{lemma}\label{hand}
There are linear coordinates on flows consisting of $g$ handle pairs $x_i,y_i$ and $l-1$ free grades, all in $V$, in which
$$\Phi_f=\sum_{i=1}^g C(x_i,y_i)+\sum_{a<b<c}\varepsilon_{abc}A(w_a,w_b,w_c)$$
where $w$ lists the $q$ coordinates. The bits $\varepsilon_{abc}$ depend only on $D$ and the coordinates.
\end{lemma}
\end{samepage}

\begin{proof}
Use the representative linear in its second entry from Proposition~\ref{prop:torus-ten}. A coboundary contributes one term at each half-edge, canceling in pairs. Since
$$f(a+b,c)=f(a,c)+f(b,c)+A(a,b,c)$$
the phase expands into terms $f(w_i,w_j)$ and alternating triples. To read off the coefficients of the former, we may use formal bilinear factors on $\mathbb F_2^q$, taking the $w_i$ to be its basis vectors and setting a single matrix entry to $1$.

Choose a spanning tree and use the grades on the other edges as the variables. For a bilinear factor multiplication is associative. Contracting the tree concatenates the cyclic words at its vertices, with the $2$ letters on each contracted edge canceling as inverses. This gives a disk with the remaining edges drawn as bands between paired boundary slots. Each variable occurs once with its unit and once with the inverse unit. Bringing partners together contributes $C(w_i,w_j)$ exactly when their ends alternate on the circle. Equivalently, the matrix of the bilinear part is the binary crossing matrix of the chords.

Here is a direct rank computation. Give the boundary intervals binary colors, changing color by $u_i$ at either end of chord $i$. The colors exist for any $u$, up to a common constant. The sum of the changes strictly between the $2$ ends of chord $i$ is the $i$-th coordinate of the crossing matrix applied to $u$. Its vanishing means precisely that colors agree along both sides of that band. Thus kernel vectors correspond to arbitrary colors on the $l$ boundary circles modulo constants. The rank is $q-l+1=2g$.

Choose a symplectic basis with radical for this matrix. On expanding again, every correction to the bilinear substitution is an alternating triple, proving the formula.
\end{proof}

Write $d=\#L_0$, $S=\sum_{u,v\in L_0}(-1)^{C(u,v)}$ and $X=2^h/8$. We use the following numbering from Lemma~\ref{lem:radical-orbits}.
$$
\begin{array}{|c|rrrrrr|}\hline
 i&1&2&3&4&5&6\\ \hline
 s&0&0&1&1&2&3\\
 t&0&1&1&0&0&0\\
 d&8&8&4&4&2&1\\
 S&-20&28&16&4&4&1\\ \hline
\end{array}
\qquad
\begin{gathered}
k=n-3,\qquad h=k-2r\\
s\le h\le k,\qquad h=k\ (2)
\end{gathered}
$$
At $s=1$ the octonion polar on a plane is nondegenerate, so $t=1$ gives the zero polar. A class is specified by the column $i$ and $h$.

Average the sign of the determinant terms over the free grades, keeping the projected handle grades fixed. The resulting function $P_D$ is invariant under simultaneous action of $\mathrm{GL}(3,2)$ because every such matrix has determinant one. We have
$$M_D=X^g\sum_{x_i,y_i\in L_0}(-1)^{\sum_i C(x_i,y_i)}P_D(x_1,y_1,\ldots,x_g,y_g)$$
since the sum over $W$ in each handle gives $2^{2r}$ and that over $H$ gives $2^{2h}$ times the condition $x_i,y_i\in L_0$. Division by $N$ leaves $X$. All free grades are averaged over $L$ since the determinants factor through it. In genus zero this proves that the value is common to all classes.

There is also a direct explanation. For graphs, Man\v cinska and Roberson~\cite{MR} characterize quantum isomorphism in the commuting operator model by planar homomorphism counts. Here, after matching the associators, Proposition~\ref{rmetric} gives a matrix solution. It intertwines the products, the caps of Section 1 and their adjoint cups. A planar diagram composes these maps in order, so its closed contraction $W_f(D)$ is unchanged. The same follows for $Z_f(D)$.

\begin{samepage}
\begin{proposition}\label{raw}
The count $Z_f(D)$ on any one test determines $n$ in this family. In positive genus we have the sharp estimate
$$|W_f(D)|\le \frac7{16} N^q$$
with equality possible on the toroidal theta graph.
\end{proposition}
\end{samepage}

\begin{proof}
Fix all grades except one handle. Up to a constant its phase is $C(x,y)+A(x,y,z)+\lambda(x)+\mu(y)$, with the extra terms pulled back from $L$. As above the normalized average is $2^{-2r}/64$ times a sum on $L_0^2$. For $d\le4$ this sum has absolute value at most $16$. At $d=8$ absorb $A(x,y,z)$ into $C$, leaving one of the first $2$ types. If $\mu\ne0$, summing over $y$ gives zero at $x=0$ and unless $\mu(x)=0$, by translation by $x$. At the $3$ remaining points the absolute sum is $4$ by the rank-$2$ calculation of Lemma~\ref{lem:radical-spectrum}.

If $\mu=0$, the row sums are $8$ at zero and $-4$ elsewhere in column $1$. In column $2$ they are $8$ at zero, $-4$ at $p$ and $4$ elsewhere. Summing against $(-1)^{\lambda(x)}$ gives absolute value at most $28$, attained for column $2$ with $\lambda=0$. Taking $r=0$ on $R_1$ gives equality in the bound. Hence $2^{1-q}Z_f(D)/N^q$ lies between $9/16$ and $23/16$. The ranges for $Z_f(D)$ are disjoint since increasing $n$ by one multiplies both endpoints by $2^q\ge4$. In genus zero the ratio is constant in $n$ by the free average, and positive by the identity labeling.
\end{proof}

\begin{samepage}
\begin{theorem}\label{minv}
The minimum number $v_g(n)$ of vertices of a separating graph of genus $g$ in radical codimension $3$ is given by
$$
\begin{array}{|c|cccc|}\hline
 & n=3,4 & n=5 & n=6 & n\ge7\\ \hline
 g=0 & \infty & \infty & \infty & \infty\\
 g=1 & 2 & 6 & 8 & 10\\
 g\ge2 & 4g-2 & 4g & 4g & 4g+2\\ \hline
\end{array}
$$
In particular, for $n\ge7$ the minimum over all surfaces is $10$, attained in precisely genera $1$ and $2$.
\end{theorem}
\end{samepage}

\begin{proof}
The sphere has already been dealt with. We first find all possibilities on the torus with fewer than $10$ vertices.

Suppose $q\le5$. Add dummy free variables if needed, averaging over them. Write $x,y$ for the handle, $z,u,v$ for the free variables and $[abc]=A(a,b,c)$. We claim that only $7$ cases need consideration. Here are all the evaluations, with the common factor $X/32$ removed.
$$
\begin{array}{|l|rrrrrr|}\hline
\Phi_f+C(x,y)&1&2&3&4&5&6\\ \hline
0&-640&896&512&128&128&32\\
{}[xyz]&704&704&320&320&128&32\\
{}[xzu]&32&416&224&128&80&32\\
{}[xzu]+[xyv]&368&368&176&176&80&32\\
{}[xzu]+[yzv]&32&224&128&80&56&32\\
{}[zuv]&-220&308&176&44&44&11\\
{}[zuv]+[xyz]&116&260&128&92&44&11\\ \hline
\end{array}
$$
To see exhaustiveness, put $U=\langle z,u,v\rangle$ for the space of formal free variables. The correction has the form
$$a[zuv]+[x,\alpha]+[y,\beta]+[xyw],\qquad \alpha,\beta\in\Lambda^2 U,\quad w\in U$$
where $[x,z\wedge u]=[xzu]$ and we extend linearly. If $a=1$, translate the free variables by combinations of $x,y$ to remove both bivectors. For example adding $x$ to $z$ toggles $[xuv]$. The remaining $w$ is zero or can be taken to be $z$.

If $a=0$, use the rank of the pair $\alpha,\beta$. Changing the basis of $x,y$ preserves $C(x,y)$ by the polar formula. Every basis change on $\Lambda^2 U$ comes from one on $U$ by duality in dimension $3$. Rank zero gives the first $2$ rows. In rank one take $\alpha=z\wedge u$, $\beta=0$. Translations of $z,u$ by $y$ remove the corresponding components of $w$, leaving zero or $v$. In rank $2$ take $\alpha=z\wedge u$, $\beta=z\wedge v$. Translating $z$ by $x,y$ and $u$ by $y$ removes all of $w$. With at most $2$ free variables the only possibilities are the first $3$ rows, and with at most one only the first $2$. With none only the first row occurs.

For the entries of the table, let $p_0$ be the average sign of the correction at $(0,0)$, let $p_1$ be the sum of its averages at $(e,0),(0,e),(e,e)$ for $e\ne0$, and let $p_2$ be its average on an independent pair. Invariance makes these definitions independent of the choices. Counting dependent pairs gives
$$M_D/X=p_0+(d-1)p_1+(S-3d+2)p_2$$
because $C$ vanishes on all $3d-2$ dependent pairs. In order down the table the triples $32(p_0,p_1,p_2)$ are
$$
\begin{gathered}
(32,96,32),\quad (32,96,0),\quad (32,48,8),\quad (32,48,0),\\
(32,24,4),\quad (11,33,11),\quad (11,33,3)
\end{gathered}
$$
Indeed averaging the sign of $[xyz]$ tests dependence. Averaging the sign of $[xzu]$ over $z,u$ gives one at $x=0$ and $1/4$ elsewhere. For $[xzu]+[yzv]$ the sum over $u,v$ requires $z$ to lie in both contraction radicals, leaving $8,2,1$ choices according to the rank of $x,y$. Finally the function equal to one at zero and $1/4$ elsewhere has mean $11/32$ and mean against any nonconstant binary character $3/32$.

\medskip
\noindent\emph{Lower bounds on the torus.} For $n\ge5$ the first $2$ tests fail. With $h=k$, columns $4,5$ agree in the first row and columns $1,2$ in the second. For $n\ge6$ columns $1,6$ agree in the third.

For $n\ge7$ the next $3$ tests fail by columns $1,2$, then $1,6$, then $4,5$, still at $h=k$. In the last row use column $5$ at $h=k-2$ and column $6$ at $h=k$. Both are allowed since $k\ge4$, and
$$44\cdot2^{k-2}=11\cdot2^k$$
so no toroidal test on $8$ or fewer vertices can separate all the classes in this range.

\medskip
\noindent\emph{Attainment on the torus.} For the $2j$-vertex rings $R_j$ and the operator $F$ of Section 3, we have $t_j=M_{R_j}=\operatorname{Tr}(F^j)-N$. The eigenvalues $1,0,\pm1/2$ give
$$t_1=XS,\qquad t_2=X(3d-2),\qquad t_3=X(3d+S)/4$$
since $t_3=t_1/4+3\cdot2^{h-s}/4$. For $n=3,4$ the theta graph $R_1$ works immediately. At $n=5$ use $R_3$. After division by $1/8$ the $7$ resulting values are $4,52,28,16,10,1,13$, all distinct.

At $n=6$ insert a spherical tetrahedron on the edge $b_1$ of $R_2$ as in Section 4. In $R_2$ the $2$ ring grades $a_i$ coincide, say with $x$. Put $b_1=z$, $b_2=y+z$. The phase of the ring is
$$C(x,z)+C(x,y+z)=C(x,y)+[xyz]$$
and insertion adds $[zuv]$, by taking face potentials $0,z,u,v$ on the tetrahedron. This realizes the last row. The possible $h$ are $3$ for all columns and $1$ for the first $4$. Multiplying the $6$ entries by $4$ gives distinct numbers disjoint from the first $4$ unscaled entries. For $n\ge7$ the $10$-vertex graph of Proposition~\ref{prop:torus-ten} has coefficients
$$\frac{512W_f(D_{10})}{N^5}=2^h c_i,\qquad (c_i)=(232,328,160,136,64,22)$$
with distinct odd parts. This proves the genus-one formula.

\emph{More handles.} For $g\ge2$ the Euler bound is $v\ge4g-2$. At equality there are no free variables. In columns $4,5$ the handle grades lie in a space of dimension at most $2$, and every determinant vanishes. The $2$ answers are $X^g S^g$, identical at $h=k$ for $n\ge5$.

If $v\le4g$, at most one free variable occurs. In columns $5,6$ the handle grades span at most a line. Again every determinant vanishes. For $n\ge7$ the $2$ inputs
$$(i,h)=(5,k-2),\qquad (i',h')=(6,k)$$
are admissible and have the same $XS$. This proves all $3$ lower bounds.

For $n=3,4$ bridge $g$ theta graphs. This gives $4g-2$ vertices and separates since the absolute values of $S$ are distinct among the available columns. For $n=5,6$ replace one theta by $R_2$. With $4g$ vertices we obtain
$$M_D=X^g Q_i S^{g-1},\qquad Q=(22,22,10,10,4,1)$$
where the odd parts of the absolute coefficients are $11\cdot5^{g-1},11\cdot7^{g-1},5,5,1,1$. Columns $3,4$ differ by a factor $4^{g-1}$, whereas a change of $h$ can only give a power of $4^g$. Columns $5,6$ can coexist here only at $n=6$, both at $h=3$, and give distinct values.

\medskip
\noindent\textit{A second graph on $10$ vertices.} For $n\ge7$ we need $2$ free variables in addition to the handle pairs. The smallest possible genus-$2$ graph with this property has $6$ independent grades and $10$ vertices. We can build it from the $3$ smallest pieces already used in the torus calculation.

Insert a spherical tetrahedron with potentials $0,x,z,t$ on the $x$ edge of a theta graph with grades $x,y,x+y$. Use the edge between faces $0,x$ for this insertion. Now cut the tetrahedral edge between faces $0,z$ and splice in $R_2$ cut on its $b_1$ edge. The $2$ new connecting edges carry the same grade $z$. Take the common ring grade to be $a$ and the other $b$-edge to have grade $b+z$.

In each splice the vertex terms are unchanged and the $2$ removed edges have the same grades as the $2$ new ones. The phases therefore add. With $x,y,z,t,a,b$ free the exponent is
$$C(x,y)+C(a,b)+[xzt]+[abz]$$
and the cyclic triples of edge numbers can be written as follows.
$$
\begin{array}{|ccccc|}\hline
 (0,2,3)&(1,2,3)&(0,4,5)&(6,7,1)&(8,9,6)\\
 (7,9,4)&(5,10,12)&(12,8,11)&(13,11,14)&(14,13,10)\\ \hline
\end{array}
$$

Following each edge to the next cyclic slot gives faces of lengths $18,9,3$. Thus the genus is $2$. In edge order the grades are
$$x,\ x,\ y,\ x+y,\ x+z,\ z,\ t,\ x+t,\ z,\ z+t,\ a,\ a,\ a+z,\ b+z,\ a+b+z$$
giving all flows, since the vertex equations hold and we recover all $6$ variables.

To evaluate, average first over $t$. If $x=0$, the sum over $z$ imposes dependence of $a,b$. This contributes $d(3d-2)$ after summing over $y$. Otherwise $z$ can only be $0,x$ and their combined contribution after averaging over $z$ is $\mathbf1_{[abx]=0}/4$. Thus $M_D=X^2T_i$ with
$$T_i=d(3d-2)+\frac14\sum_{0\ne x\in L_0}\Lambda_x B_x,\qquad
\Lambda_x=\sum_{y\in L_0}(-1)^{C(x,y)},\quad B_x=\sum_{\substack{a,b\in L_0\\ [abx]=0}}(-1)^{C(a,b)}$$
with $\Lambda_x$ the signed row sum. For $d\le4$ this gives $d(3d-2)+(S-d)S/4$.

For $d=8$ there are $22$ dependent ordered pairs. The independent pairs counted in $B_x$ are the $6$ ordered bases of each of the $3$ planes containing $x$. In column $1$ all these bases have negative sign, giving $(\Lambda_x,B_x)=(-4,4)$. In column $2$ the sign on a plane is negative exactly when it contains $p$. At $x=p$ we obtain the same pair $(-4,4)$, and for each other $x\ne0$ we obtain $(4,28)$ since just one plane contains both $x,p$. Consequently
$$T=(148,340,88,40,10,1)$$
for the $6$ columns. Bridge on $g-2$ theta graphs to obtain $4g+2$ vertices and $M_D=X^gT_i S^{g-2}$. The odd parts of the absolute coefficients are
$$37\cdot5^{g-2},\qquad 85\cdot7^{g-2},\qquad 11,\qquad 5,\qquad 5,\qquad 1$$
and the $2$ columns with odd part $5$ have ratio $4$. This cannot be absorbed by a power of $4^g$. Hence the column and then $h$ are recovered. This proves the last line of the table.
\end{proof}

We can also keep several counts separately. Define the cost of a family as its total number of vertices, and its maximum size as the number of vertices of its largest member.

\begin{samepage}
\begin{theorem}\label{cost}
Among separating families, the least cost and least maximum size are attained simultaneously, as follows.
$$
\begin{array}{|c|cc|c|}\hline
 n &\text{cost}&\text{maximum size}&\text{tests}\\ \hline
3,4&2&2&R_1\\
5,6&6&4&R_1,R_2\\
\ge7&10&6&R_2,R_3\\ \hline
\end{array}
$$
Every simultaneous optimum gives the same list of normalized evaluations up to order. If all tests must have genus $g\ge2$, both minima equal $v_g(n)$.
\end{theorem}
\end{samepage}

\begin{proof}
For fixed $g\ge2$ the lower bounds used the same pair on every smaller graph. For unrestricted genus the first line is immediate. At $n=5,6$ the ratio $t_1/t_2$ takes the values
$$-10/11,\quad14/11,\quad8/5,\quad2/5,\quad1,\quad1$$
in column order. The last $2$ columns coexist only at $n=6$ and $h=3$, where $t_2$ distinguishes them. Once the column is known $t_2$ gives $h$. A family of cost at most $4$ fails, since even all $2$-vertex tests give only $t_1$ and a common value. To attain both minima the $4$-vertex test must give $t_2$ and the other must give $t_1$.

For $n\ge7$ we have
$$\frac{t_3}{t_2}=\left(\frac1{22},\frac{13}{22},\frac7{10},\frac25,\frac58,1\right)_i$$
so the ratio recovers the column, and $t_2$ gives $h$. The pair $(5,k-2),(6,k)$ agrees on all tests with at most $4$ vertices. For cost at most $8$ the only possibility left is $6+2$. A torus test on $6$ vertices gives $t_1,t_2$ or $t_3$ by the first $3$ rows of the table. The first pair excludes $t_1,t_2$. The pair $(4,k-2),(6,k)$ agrees on $t_1,t_3$ and on every genus-$2$ test with $6$ vertices, where its values are $(XS)^2$. This also excludes $6+2+2$. For $6+4$ the same pairs force $t_3,t_2$ respectively.

Indeed the first pair also agrees on all $6$-vertex tests in genus $2$, since its values of $XS$ coincide. Hence the $6$-vertex test has to be toroidal of the third type, and the second pair then forces $t_2$.
\end{proof}

The program \texttt{graph\_tests.py} checks the short torus tests, the genus-$2$ graph and the costs in small dimensions.

\section{The algebra of graph evaluations}

We keep the same family. Separating the columns by dividing $2$ measurements is different from generating all measurements by sums and products. Here a third ring plays a role.

\begin{samepage}
\begin{theorem}\label{algeval}
Every normalized odd evaluation of genus $g$ is a homogeneous polynomial of degree $g$ in $t_1,t_2,t_3$ with rational coefficients independent of $n$. In the linear coordinates
$$X=\frac{4t_3-t_1-t_2}{2},\qquad Y=\frac{4t_3-t_1}{3},\qquad Z=t_1$$
the full ideal of homogeneous relations for every fixed $n\ge6$ is generated by
$$
\begin{aligned}
 Z^2+(3Y-32X)Z-24Y^2+132XY-80X^2&=0\\
 (Y-8X)(Y-4X)(Z-3Y+2X)&=0
\end{aligned}
$$
In particular the dimensions of the spaces spanned at each genus, starting with the sphere, are $1,3,5,6,6,\ldots$.
\end{theorem}
\end{samepage}

\begin{proof}
We have $X=2^h/8$, $Y=Xd$ and $Z=XS$. Bridge joins realize every monomial of positive degree in the $3$ traces by connected diagrams. After division by $X^g$ their linear combinations give all polynomials in $d,S$ of degree at most $g$. The planar theta graph gives the constant one.

To express an arbitrary diagram in this way, group the handle lists of Section~\ref{sec:small} by their span $U\subset L_0$ and by
$$B=\sum_i x_i\wedge y_i\in\Lambda^2 U$$
where $j=\dim U\le3$. Write $C=C_{\mathbb O}+b$. The dependence on $b$ is precisely $(-1)^{b(B)}$. With this sign omitted the sum for given $U,B$ depends only on $j$ and on whether $B$ vanishes. Indeed a basis change in $L$ preserves $C_{\mathbb O}$ and the determinant average, and acts transitively on the pairs of each kind. Every bivector different from zero here specifies a plane, with $6$ ordered bases.

Denote these partial sums by $a_j$ for $B=0$ and $b_j$ for $B\ne0$, taking missing sums to be zero. Compute them in $L$ without a restriction on $L_0$. Counting $j$-spaces by ordered bases gives
$$
\frac{M_D}{X^g}=\sum_{j=0}^3 a_j\prod_{i=0}^{j-1}\frac{d-2^i}{2^j-2^i}
+\left(b_2+\frac{d-4}{4}b_3\right)\frac{3d-2-S}{6}
$$
since each plane lies in $(d-4)/4$ spaces of dimension $3$ inside $L_0$. Indeed the $3d-2$ dependent pairs contribute positively to $S$, and each plane contributes $-6(-1)^{b(B)}$. For $d<4$ the plane sum is zero.

The matrix of the $2g$ handle columns in a basis of $U$ has row space of dimension $j$ in the standard symplectic $2g$-space. Its pairing matrix is that of $B$. For $B=0$ we have $j\le g$. Otherwise its rank is $2$, so its radical has dimension $j-2\le2g-j$. Thus $j\le g+1$ and the term indexed by $b_j$ has degree at most $j-1\le g$. This proves the claimed generation, with rational coefficients computed entirely in dimension $3$.

For $n\ge6$ all $6$ columns occur. The $5$ functions $1,d,d^2,S,dS$ are independent. In a vanishing linear combination, subtract the $2$ columns at $d=8$ and then those at $d=4$. This kills both coefficients involving $S$. A quadratic vanishing at $1,2,4,8$ is zero. Adding $d^3$ gives $6$ independent functions by the same argument. Thus degree $3$ and every higher degree suffice for all functions on the $6$ columns. This proves the dimension count, since in degree one $1,d,S$ are independent.

Finally both displayed relations vanish on the $6$ columns by substitution. The quadratic shares no factor with the cubic, as seen by restricting it to each of the $3$ lines. In a polynomial ring in $3$ variables their multiples intersect in the multiples of their product. Counting homogeneous dimensions in the quotient therefore gives the series
$$\frac{(1-u^2)(1-u^3)}{(1-u)^3}=1+3u+5u^2+\frac{6u^3}{1-u}$$
which agrees in all degrees with the dimensions just proved. This proves completeness of the $2$ relations.
\end{proof}

How many vertices do we need to span all the evaluations? For a bridge join of $g\ge1$ rings $R_{j_1},\ldots,R_{j_g}$ with $1\le j_i\le3$, Euler's formula gives
$$l=1+\sum_{i=1}^g(j_i-1),\qquad v=4g+2l-4$$
Each extra face costs $2$ vertices. Using $R_3$ throughout gives $2g+1$ faces. Allowing other diagrams gives a bound on the number of faces independent of $g$.

\begin{samepage}
\begin{theorem}\label{filtration}
For $n\ge6$ the dimensions of the spans of $M_D$ for connected diagrams of genus $g$ with at most $l$ faces are
$$
\begin{array}{|c|ccc|}\hline
 & l=1&l=2&l\ge3\\ \hline
 g=1&1&2&3\\
 g=2&2&4&5\\
 g\ge3&3&5&6\\ \hline
\end{array}
$$
For $n=3,4,5$ truncate each entry at $2,4,5$ respectively. In particular for $n\ge6$ and $g\ge1$ the least vertex bound giving the full span is $4g+2$.
\end{theorem}
\end{samepage}

\begin{proof}
Divide by $X^g$ and work on the $6$ columns of Section~\ref{sec:small}. The torus follows from the first $3$ rows of the small table, realized by the rings $R_1,R_2,R_3$. For $g\ge2$ start with $g$ copies of $R_1$ joined by bridges, giving $S^g$. To raise genus we can always bridge on more copies, multiplying by $S$ each time and preserving the number of faces.

Splice $R_2$ on the $b_1$ edge with a theta graph, or with another copy of $R_2$ on its $b_1$ edge. Call the divided values $U,J$, respectively. They have genus $2$ and respectively $1$ and $2$ faces. Indeed the $b_1$ edge meets distinct faces. The splice joins these to the faces on the other side, merging them into one if that side has just one face. For $V_3$ splice a theta into each of the $3$ edges bounding one face of a spherical tetrahedron. Each splice merges the chosen face with one more face. This gives one face in genus $3$, with divided value $V_3$.

With $\Lambda_z,B_z$ as in the genus-$2$ calculation, extend $B_z$ to $z\in L$ by the same definition and put $D_z=2B_z-S$. At fixed $b_1$ grade $z$, the $R_2$ handle contributes $D_z$ by the phase $C(x,y)+[xyz]$. Thus
$$U=\sum_{z\in L_0}\Lambda_z D_z,\qquad J=\frac18\sum_{z\in L} D_z^2,\qquad V_3=\sum_{x,y,z\in L_0}\Lambda_x \Lambda_y \Lambda_z(-1)^{[xyz]}$$
using tetrahedral potentials $0,x,y,z$ with $0$ on the common face. The values are
$$
\begin{aligned}
 U-S^2&=(-1344,192,0,0,0,0)\\
 V_3-S^3&=(21504,-3072,0,0,0,0)\\
 J&=(736,736,136,136,16,1)
\end{aligned}
$$
by the row sums in Section~\ref{sec:small}. Indeed $\Lambda_0$ is $d$ and $D_0=S$. For $d=4$, the $4$ values of $D_z$ on the plane are $S$ and those off it are $20-S$. For $d=8$, the difference $V_3-S^3$ comes from the $168$ ordered bases, of which $72$ contain $p$ in column $2$.

For one face, add $US^{g-2}$ and, for $g\ge3$, $V_3S^{g-3}$ to the initial test. The second difference is $-16$ times the first, but the first gets an extra factor of $S$. Since $-20\ne28$, the resulting differences span the first $2$ coordinates for $g\ge3$. For $2$ faces add $QS^{g-1}$ and $JS^{g-2}$, where $Q=3d-2$. On columns $3$ through $6$, after dividing by $S^{g-2}$, the initial test and these $2$ tests give
$$
\begin{pmatrix}
256&16&16&1\\
160&40&16&1\\
136&136&16&1
\end{pmatrix}
$$
of rank $3$ even on its first $3$ columns. Every one-face test agrees there with the initial test, since all determinants vanish on a plane. Every test with at most $2$ faces agrees with it on the last $2$ columns, since the handles lie on at most a line. On these columns $R_3$ joined to $g-1$ theta graphs gives $(\frac52\,4^{g-1},1)$ in place of $(4^g,1)$, changing the ratio.

Thus the successive dimension gains for $1,2,3$ faces are at least $(2,2,1)$ for $g=2$ and $(3,2,1)$ for $g\ge3$. These add up to $5$ and $6$, the full dimensions in Theorem~\ref{algeval}. Any strict inequality at an intermediate step would exceed that total.

For smaller $n$ keep just the first $2,4,5$ columns respectively. For $n=3$ the first $2$ one-face tests are independent at $g\ge2$. For $n=4$ and $g\ge3$ the differences span the first $2$ coordinates, and the first $2$ rows of the last matrix separate the other $2$. At $g=2$ the determinant of $S^2,QS,U-S^2,J$ on the first $4$ columns is $-2866544640$. At $n=5$ the $5$ quadratic functions remain independent since $d$ still takes $3$ distinct values. The same restrictions on the ring values prove the first line. This proves the truncations.
\end{proof}

The ranks and the $3$ additional diagrams are checked by \texttt{graph\_tests.py}.

\section{Alignment and the nucleus}

We return to the size of a solution between the odd algebras. Assume that the common associator has radical $K$ of codimension $3$. After identifying the quotient spaces with $\mathbb F_2^3$, we can align the 2 volume forms. For the corrections $b,b'$ of Section 2 we use the following notation.

Consider 2 refinements with parameters $(r,s,t)$ and $(r',s',t')$. Put
$$\Delta=\max\{|r-r'|,\ |(r+s)-(r'+s')|\}$$
and set $\eta=1$ in the following $2$ mutually exclusive cases, and $\eta=0$ otherwise.

\begin{samepage}
\begin{enumerate}
\item $s=s'$ and $t\ne t'$.
\item The unordered pair of labels $(s,t),(s',t')$ is $\{(0,0),(1,1)\}$.
\end{enumerate}
\end{samepage}

The integer $\Delta$ compares the symplectic ranks before and after the mixed pairings are taken into account. The extra term $\eta$ records a mismatch on the unpaired quotient directions.

\begin{samepage}
\begin{proposition}
For some $\rho\in\operatorname{Stab}(A)$ the aligned corrections satisfy
$$\operatorname{rank}(b+\rho^*b')\le 2(\Delta+\eta)$$
so in particular there is a solution of size $2^{\Delta+\eta}$.
\end{proposition}
\end{samepage}

\begin{proof}
By symmetry of the rank problem assume $r\ge r'$ and put $d=r-r'$. Align $r'$ common symplectic planes of $K$. Use an additional $d$ planes for the first form. Choose dual coordinates $x_1,x_2,x_3$ on $L$. In each form the $s$ or $s'$ matching pairs link the first $s$ or $s'$ coordinates to distinct radical basis vectors of its restriction to $K$. Use identical pairs for the first $\min(s,s')$ coordinates, outside the $r$ planes. If $s>s'$, put all extra pairs outside these planes. If $s'>s$, use as many as possible of the $2d$ vectors of the additional planes for the extra pairs of the second form, using fresh vectors outside the planes for the rest. The inequalities $2r+s\le k$ and $2r'+s'\le k$ ensure enough room.

In the sum of the $2$ forms, eliminating the $d$ planes contributes rank $2d$. Each plane paired to $2$ extra coordinates adds their wedge to the residual form on $L$, as is seen by orthogonalizing the $2$ coordinates against that plane. This wedge can be canceled by the free shear in the second form. Planes paired to at most one coordinate give zero correction. The unmatched pairs have joint rank $2c$, where
$$c=\max\{0,s-s',s'-s-2d\},\qquad d+c=\Delta$$
by the choice of common pairs. It suffices to arrange the final difference on $L$ to have rank at most $2\eta$. Take the trailing subspace where the first $\max(s,s')$ coordinates vanish. The form with the larger matching rank prescribes only its restriction there. The $2$ restrictions can be made equal if the subspace has dimension at most one, or if $s=s'$ and $t=t'$. In the remaining unequal-rank case the matching ranks are zero and one. On the trailing plane a rank-$2$ form on $L$ can restrict either to zero or to a rank-$2$ form, by choosing its radical inside or outside that plane. A zero form restricts only to zero. Exactly the $2$ stated exceptions remain, each costing at most one wedge since $\dim L=3$. The shear freedom extends a matching restriction to matching forms on $L$. By subadditivity we thus have
$$\operatorname{rank}(b+\rho^*b')\le 2d+2c+2\eta=2(\Delta+\eta)$$
for the alignment $\rho$ just constructed.

By Proposition~\ref{rmetric} the aligned difference gives a solution of size $2^j$ with $j\le \Delta+\eta$. Taking $2^{\Delta+\eta-j}$ copies in direct sum gives the asserted size.
\end{proof}

We now examine solutions with arbitrary support on the grades. As in Section 1 a solution of size $m$ gives a unital multiplicative map $\Phi:E\to E'\otimes M_m(\mathbb C)$. We write $\mathcal N,\mathcal N'$ for the nuclei of the source and target.

The unitary also intertwines the projections onto the nuclei. Indeed, for the bracketings $m_L,m_R$ of a triple the product $m_Lm_R^*$ is intertwined by composing the multiplicativity equations and using unitarity. At grade $v$ its diagonal entry is
$$\sum_{x,y\in V}(-1)^{A(x,y,v)} =\begin{cases}(\#V)^2&v\in K,\\ (\#V)^2/4&v\notin K\end{cases}$$
by summing the additive character in $y$ and using contraction rank $2$ off $K$. The first eigenspace is exactly the nucleus $\mathcal N$, since with fixed second and third inputs different first grades cannot cancel in an associator. In particular $\Phi(\mathcal N)\subset \mathcal N'\otimes M_m$.

Put $a=2^r$ and $h=k-2r$. With the coordinates above choose the sign table as the product of a symplectic factor on $W$, the octonion factor on $L$, the phase $(-1)^{\beta(z,v)}$ on inputs $(z,u),(z',v)\in H\oplus L$, and a bilinear phase on $L$ representing the remaining alternating difference. Here $\beta=b|_{H\times L}$. The symplectic factor is $M_a$ by the tensor products of Pauli matrices, whose ordered monomials are a basis. Hence
$$\mathcal N=M_a\otimes\mathbb C[H]=\bigoplus_{i\in\widehat H}M_a$$
by Fourier decomposition on $H$. Write $e_i$ for the central idempotents of $\mathcal N$ corresponding to these vertices. For the signed basis element $z_u$ of grade $u\in L$ we have
$$z_u e_i=e_{i+\beta(-,u)}z_u$$
with characters written additively. Consequently the vertices fall into components of $2^s$ vertices, the cosets of the image of $L\to\widehat H$. The sum of the idempotents in a component is central in $E$ and lies in its nucleus. Thus $E$ is a direct sum of the resulting component algebras.

The corner $e_i E e_i$ is $M_a\otimes F_{s,t}$, where $F_{s,t}$ is the sign algebra on $L_0$. The following list uses the complexified octonions $\mathbb O_{\mathbb C}$ and their other commutation type of twist $S$.
$$
\begin{array}{|c|cc|}\hline
s & t=0 & t=1\\\hline
0&\mathbb O_{\mathbb C}&S\\
1&M_2(\mathbb C)&\mathbb C^4\\
2&\mathbb C^2&\\
3&\mathbb C&\\ \hline
\end{array}
$$
Indeed on a plane the original octonion commutation form is nondegenerate, and the unique nonzero alternating correction cancels it. On a line all products commute. In dimension $3$ all nonzero alternating corrections have rank $2$ and are equivalent under $\mathrm{GL}(L)$. The algebra $S$ is not alternative. Choose independent grades $u,v$ with correction one and complete them by $w$ to a basis. The first $2$ units now commute, and their $2$ additive associators with the third unit after interchanging them are equal and nonzero. This violates polarized left alternativity.

Each component is simple. In fact an ideal is invariant under $L_{z_u}L_{z_v}L_{z_{u+v}}^{-1}$, where the inverse preserves the ideal since the translation has finite order. Up to a constant sign these operators act on grades by $(-1)^{A(u,v,-)}$. The resulting characters separate the $L$-grades, so character averaging projects the ideal onto each such grade. A nonzero homogeneous part can be translated into $\mathcal N$ by a signed unit. Its nonzero intersection with $\mathcal N$ contains a whole matrix summand. Translation by a unit and its inverse transports the corresponding idempotent to every vertex of that component, whence the entire component belongs to the ideal. The same character projection argument with right translations shows that $\mathbb O_{\mathbb C}$ has no proper nonzero right ideal. In that case each grade is one-dimensional and every basis unit is invertible.

\section{The least matrix size}

Write $a'=2^{r'}$. At a target vertex $j$, the map on $\mathcal N$ is a unital representation of $\bigoplus_i M_a$ on dimension $a'm$. Write $\mu_{ji}$ for the multiplicity of its $i$-th block. For a fixed target component $J$, write
$$a\sum_i\mu_{ji}=a'm,\qquad n_i=\sum_{j\in J}\mu_{ji}$$
for the dimension equation at each vertex $j$ and the total multiplicity at $i$, respectively.

\begin{samepage}
\begin{lemma}\label{ra:balance}
The multiplicity $n_i$ is constant on each source component. In particular
$$a\mid a'm,\qquad 2^sa\mid 2^{s'}a'm$$
at the vertex and component levels respectively.
\end{lemma}
\end{samepage}

\begin{proof}
Write $\Phi_J$ for projection of $\Phi$ onto the target component tensored with $M_m$. On that algebra, left multiplication by $\Phi_J(z_u)$ is invertible. Indeed $z_u^2$ is a sign times the identity and $L_{z_u}^2$ is that same sign times the identity by alternation. Multiplicativity gives
$$L_{\Phi(z_u)}=U(L_{z_u}\otimes 1)U^*$$
as a matrix on $E'\otimes\mathbb C^m$, acting on each matrix column, and this identity of squares restricts to the component. Since $\Phi_J(e_i)$ lies in the nucleus, the relation $z_ue_i=e_{i+\beta(-,u)}z_u$ shows that this invertible operator maps the left image of $\Phi_J(e_i)$ bijectively onto the corresponding shifted image.

Every target vertex has $8$ left grades, one for each $v\in L$, with matrix space $M_{a'm}$ in each grade. Left multiplication by the idempotent at vertex $j$ coming from $e_i$ acts on each such space by a matrix of rank $a\mu_{ji}$. The dimension of the left image is therefore
$$\sum_{j\in J}8a'm\,a\mu_{ji}=8a'm\,a n_i$$
and the bijections give the constancy of $n_i$. Summing over the $2^s$ vertices in each source component now gives the second divisibility. The first was the vertex dimension equation.
\end{proof}

\medskip
\noindent\textit{The $2$ exceptional obstructions.} Apply the lemma in both directions to obtain $2^\Delta\mid m$. It remains to rule out $m=2^\Delta$ when $\eta=1$. Assume this equality. A source component with a nonzero image under $\Phi_J$ embeds by simplicity. We will use the following elementary observation. If the image of $e_i$ in $J$ is supported at just one vertex and its multiplicity there is one, then there is a unital embedding $F_{s,t}\to F_{s',t'}$. In fact its image idempotent has rank $a$ in $M_{a'm}$. After choosing a matrix basis its corner is $M_a\otimes F_{s',t'}$, and the source matrix units can be identified with the full $M_a$ in this corner. The commutant of those matrix units in the corner consists of $1\otimes F_{s',t'}$, as follows by expanding in any basis of the second factor. This gives the stated embedding.

First let $s=s'$ and orient the comparison with $r\ge r'$. Then
$$a'm=a,\qquad \sum_i n_i=2^{s'}=2^s$$
so each target vertex receives exactly one source block. By the lemma, precisely one source component contributes, with $n_i=1$ on that component. The observation gives an isomorphism of the equal-dimensional corner factors. This is impossible for different $t$ by alternativity when $s=0$ and commutativity when $s=1$.

For the second exception first take the direction from $(s,t)=(1,1)$ to $(s',t')=(0,0)$ when $r\ge r'$. Now $a'm=2a$ and the single vertex of $J$ receives exactly one component, once at each of its $2$ source vertices. The observation would embed $\mathbb C^4$ unitally into $\mathbb O_{\mathbb C}$. Every element of the latter satisfies a quadratic polynomial by octonion conjugation, whereas an element with $4$ distinct coordinates in $\mathbb C^4$ has minimal polynomial of degree $4$.

The remaining direction is from $(s,t)=(0,0)$ to $(s',t')=(1,1)$ with $r>r'$. Here $a'm=a$. Each target vertex receives a single source block. If the $2$ vertices of $J$ receive distinct blocks, the observation would embed an $8$-dimensional algebra into dimension $4$. Thus the same source vertex supplies both. Choose bases at both vertices identifying the source matrix units with the same standard units. Removing the common matrix factor then gives a unital embedding
$$\psi:\mathbb O_{\mathbb C}\to F$$
where $F$ is the target component with its matrix factor removed. Indeed the $2$ changes of basis act by conjugation by an invertible element of the nucleus. The matrix units now act as constant matrices on both vertices, and taking their commutant gives $F$.

Write $p,q$ for its $2$ nuclear vertex idempotents. Then $pFp=\mathbb C^4$ and $\dim pFq=4$, since $4$ grades at $p$ go to each vertex. The row map $x\to p\psi(x)$ is injective. Its kernel is a right ideal because $p$ is nuclear, and it does not contain the unit. The right ideal assertion for the octonions proved above applies. The space
$$T=\{x\in\mathbb O_{\mathbb C}:p\psi(x)q=0\}$$
has dimension at least $8-4=4$. For $x\in T$ we have $p\psi(x)=p\psi(x)p$. Consequently for $x,y\in T$ nuclearity gives
$$p\psi(xy)=p\psi(x)p\psi(y)p$$
so $xy\in T$. The row map now embeds $T$ unitally into $pFp$. Both spaces must have dimension $4$, giving $T\simeq\mathbb C^4$, again impossible.

These obstructions give the exact minimum for one volume.

\begin{samepage}
\begin{theorem}[Matrix minimum]\label{ra:minimum}
For $2$ refinements with parameters $(r,s,t)$ and $(r',s',t')$, let $\Delta,\eta$ be as in Section 7. The least size of a solution between the refinements satisfies
$$m_{\min}=2^{\Delta+\eta},\qquad \log_2 m_{\min}=\frac12\min_{\rho\in\operatorname{Stab}(A)} \operatorname{rank}(b+\rho^*b')$$
and every possible $m$ is divisible by $2^\Delta$.
\end{theorem}
\end{samepage}

\begin{proof}
The divisibility condition gives $2^\Delta\mid m$. If $\eta=1$, the exceptional obstructions exclude equality, so $m\ge 2^{\Delta+\eta}$ in both cases. The construction attains this bound. Each linear alignment supplies a matrix solution, so
$$\Delta+\eta\le \frac12\operatorname{rank}(b+\rho^*b')$$
for every $\rho\in\operatorname{Stab}(A)$. This proves optimality of the aligned rank.
\end{proof}

\begin{samepage}
\begin{example}
Take $k=2$ and fix $(r,s,t)=(1,0,0)$. Both nuclear constraints permit $m=2$ in the following comparisons, but the row obstruction distinguishes them. We have
$$m_{\min}=\begin{cases}4 & (r',s',t')=(0,1,1)\\ 2 & (r',s',t')=(0,1,0)\end{cases}$$
so changing only $t'$ halves the minimum.
\end{example}
\end{samepage}

\section{Nuclear bounds and the rank metric}

\begin{samepage}
\begin{corollary}
Let $E,E'$ be any $2$ binary cubic sign algebras with their standard orthonormal bases, possibly with inequivalent alternating trilinear associators $A,A'$. On the first side write $V$ for the grade space, $C$ for the commutation exponent and
$$
\begin{gathered}
 K=\operatorname{rad}A,\quad 2r=\operatorname{rank} C|_{K\times K},\quad H=\operatorname{rad}(C|_{K\times K}),\\
s=\operatorname{rank}\bigl(H\to(V/K)^*,\ z\to C(z,-)\bigr)
\end{gathered}
$$
and use primes for the other side. If a multiplicative unitary with coefficients in $M_m(\mathbb C)$ exists, then $\dim V=\dim V'$, $\dim K=\dim K'$ and
$$2^{\max\{|r-r'|,\, |(r+s)-(r'+s')|\}}\ \mid\ m$$
for the coefficient size $m$. If $s=s'$ and $m=2^{|r-r'|}$, the following further condition is necessary. Choose a symplectic complement $W$ of $H$ in $K$ and a complement $L$ of $K$ with $C(W,L)=0$, and put $L_0=\{u\in L:C(H,u)=0\}$. Make the corresponding choices on the primed side. The sign algebras restricted to $L_0,L'_0$ must be isomorphic as abstract complex algebras.
\end{corollary}
\end{samepage}

\begin{proof}
The first dimension equality follows from unitarity. At grade $v$, summing the character in its second variable gives
$$m_Lm_R^*e_v=(\#V)^2\,2^{-\operatorname{rank} A(v,-,-)}e_v$$
for the overlap operator. Its top eigenspace is exactly the span of $K$. Thus the dimensions of the radicals agree and the nuclear restriction remains valid.

The commutation exponent is bilinear on $K\times V$ by polarization. Consequently $H\to(V/K)^*$ is well defined, and the orthogonal lift $L$ exists by correcting with vectors of $W$. Take the original factor restricted to $L$, a symplectic factor on $W$, and the pairing phase $(-1)^{C(z,v)}$ for $z\in H$ in the first argument and $v\in L$ in the second. Their product reproduces the original commutation and associator exponents. The phase adjustment in Section 1 gives the required unitary identification. Thus the same nuclear decomposition has blocks $M_{2^r}$ and components of $2^s$ vertices, each vertex having $\#(V/K)$ left grades. The corner at any vertex is $M_{2^r}$ tensored with the restricted sign algebra on $L_0$. The argument proving simplicity also applies, since the characters $(-1)^{A(u,v,-)}$ separate quotient grades by the definition of $K$.

The proof of Lemma~\ref{ra:balance} now applies with the factor $8$ replaced by $\#(V'/K')$. Applying it in both directions gives the divisibility. At equality when $s=s'$, orient the comparison with $r\ge r'$. Exactly one source vertex occurs at each target vertex, with multiplicity one, and each contributing source vertex appears once in a fixed target component. The corner argument of Section 8 gives an embedding between the $2$ restricted algebras. Their dimensions agree since $\dim L_0=\dim V-\dim K-s$ and likewise on the other side.
\end{proof}

\medskip
\noindent\textit{The metric for one volume.} Delsarte~\cite{Del} takes the rank of the difference as a distance on bilinear forms. On the space of alternating forms studied by Delsarte and Goethals~\cite{DG} the ranks are even, so we use half the rank. In the volume quotient family we minimize this distance over the stabilizer of the volume. The resulting orbit distance has a graph description. Join $2$ classes if some representative of one differs from a representative of the other by a rank-$2$ alternating form. Each edge can be transported by the stabilizer to start at any representative of its source. A path of length $j$ therefore gives a difference of rank at most $2j$. Conversely every rank-$2j$ difference is the sum of $j$ rank-$2$ wedges by choosing symplectic coordinates. The successive partial sums give a walk, allowing repetitions, of length at most $j$. Thus the graph distance is
$$d([b],[b'])=\frac12\min_{\rho\in\operatorname{Stab}(A)}\operatorname{rank}(b+\rho^*b')=\log_2\delta(E,E')$$
by Theorem~\ref{ra:minimum}.

Dr\'apal and Vojt\v echovsk\'y~\cite{Dra} connect code loops with the same associator by cyclic and dihedral changes. Using the distinguished central sign, a cyclic change adds a linear form to $P$ and leaves $b$ fixed. A dihedral change adds the indicator of a coset, say $\ell\ell'$ for independent linear forms $\ell,\ell'$. Its polar is $\ell\wedge\ell'$, and every such wedge occurs. Thus a dihedral change gives an edge unless the $2$ forms are already equivalent. The distance above counts the least number of these changes up to relabeling.

For dimensions $3$ through $8$ the numbers of forms, classes and ordered pairs are
$$
\begin{array}{|c|rrrrrr|}\hline
\dim V&3&4&5&6&7&8\\
 \text{Forms}&8&64&1024&32768&2097152&268435456\\
 \text{Classes}&2&4&7&10&13&16\\
 \text{Ordered pairs}&4&16&49&100&169&256\\ \hline
\end{array}
$$
where the class counts agree with Corollary~\ref{cor:counts}. For higher-dimensional reduced associators the general question is whether unrestricted coefficients can improve strictly on all linear alignments.

The finite distance matrices use \texttt{distance.py} and \texttt{cuda\_distance.py}. The comparison runs through \texttt{check.py}.

\medskip
\noindent\textit{Two algebras at the threshold.} At $n=7$ take coordinates $u_1,u_2,u_3$ on $L$ and $z_1,z_2,z_3,z_4$ on $K$. Write $P_{\mathbb O}(u)=\mathbf1_{u\ne0}$. Take the square maps
$$
\begin{aligned}
 P(u,z)&=P_{\mathbb O}(u)+z_1z_2+z_3u_1+z_4u_2\\
 P'(u,z)&=P_{\mathbb O}(u)+z_1u_1+z_2u_2+z_3u_3
\end{aligned}
$$
The cubic part is the same. In the first product one symplectic pair leaves $2$ independent pairings with $L$. In the second all $3$ quotient coordinates are paired directly. Thus we get
$$
\begin{array}{|c|ccc|ccc|}\hline
 & (r,s,t)&(i,h)&X&t_1&t_2&t_3\\ \hline
 P &(1,2,0)&(5,2)&1/2&2&2&5/4\\
 P'&(0,3,0)&(6,4)&2&2&2&2\\ \hline
\end{array}
$$
Thus the third ring detects this pair, even though no connected graph on $6$ vertices works for all pairs. The base-$2$ logarithm of the minimum coefficient size in Theorem~\ref{ra:minimum} is
$$\Delta+\eta=\max\{|1-0|,|(1+2)-(0+3)|\}=1$$
so the $2$ products are inequivalent over the scalars and admit precisely the even matrix sizes by the lower bound and direct sums. We can even see the size-$2$ solution directly.

Permute the $4$ radical coordinates in the second product so its extra terms are $z_3u_1+z_4u_2+z_1u_3$. The difference of the $2$ square maps is now $z_1(z_2+u_3)$. For the $2$ Pauli matrices
$$U=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad V_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix}$$
attach $V_0^{z_2+u_3}U^{z_1}$ to the grade $(u,z)$. Commuting $U$ past $V_0$ in the product of $2$ such matrices gives exactly the sign $(-1)^{z_1(z'_2+u'_3)}$. Choosing this bilinear factor for the difference realizes the desired equivalence. The script \texttt{graph\_tests.py} checks the traces and the product signs.

\section{All sizes for octonion blocks}

Aranda-Orna and C\'ordova-Mart\'inez~\cite{AC} classify group gradings on tensor products of a Cayley algebra and a Hurwitz algebra. In our problem the grading of every octonion block is fixed at the outset, but the matrices relating the products need not respect these blocks.

We now treat the alignment question and all possible sizes for sums of volume forms, including the 2 exceptions of Section 8. Write $b$ for the number of blocks. Let $V=K\oplus L$ with $L=(\mathbb F_2^3)^b$, $b\ge1$, and let $A$ be the pullback of the sum of the $b$ volume forms. On $L$ write $C_0$ for the sum of the octonion commutation exponents. As in Section~2 the correction $C+C_0$ is alternating bilinear. Apply the symplectic splitting of Section~9 to $K=W\oplus H$, choosing $L$ orthogonal to $W$ for the correction. Put
$$B=(C+C_0)|_{L\times L},\qquad U_0=\{C(z,-)|_L:z\in H\}\subset L^*,\qquad \dim U_0=s$$
and write $U_0^\perp$ for the annihilator in $L$. Only the restriction of $B$ to $U_0^\perp$ matters for fixed pairings. Indeed shearing $L$ by a map to $H$ changes $B$ by an arbitrary member of $U_0\wedge L^*$, which is precisely the kernel of restriction. Make independent choices for the second product. For $\rho\in\mathcal P=\mathrm{GL}(3,2)^b\rtimes S_b$ define
$$\ell_\rho=\dim(U_0\cap\rho^*U'_0),\qquad T_\rho=(U_0+\rho^*U'_0)^\perp,\qquad c_\rho=\frac12\operatorname{rank} ((B+\rho^* B')|_{T_\rho\times T_\rho})$$
so that $c_\rho$ measures the residual rank after both sets of pairings have been removed.

\begin{samepage}
\begin{theorem}\label{ra:spectrum}
With these hypotheses put
$$e=\max\{r-r'+s,r'-r+s'\} +\min_{\rho\in\mathcal P}(c_\rho-\ell_\rho)$$
so that the set of all finite coefficient sizes is
$$\mathcal S=2^e\mathbb N_{>0},\qquad e=\frac12\min_{\sigma\in\operatorname{Stab}(A)} \operatorname{rank}(C+\sigma^*C')$$
where $\operatorname{Stab}(A)$ acts on the full grade space $V$. In particular for one block every size is divisible by $2^{\Delta+\eta}$, including both exceptions of Theorem~\ref{ra:minimum}.
\end{theorem}
\end{samepage}

\begin{proof}
\emph{Alignment.} Fix $\rho$ and transport the primed quotient by it. Denote the resulting intersection dimension and half rank by $\ell,c$. Suppose first that $d=r-r'\ge0$. Choose bases of the $2$ pairing spaces starting with the same $\ell$ functionals. Their remaining lists are independent modulo the common space, jointly as well as separately. Align $r'$ symplectic planes and use $d$ additional planes on the first side. Use the same $\ell$ radical coordinates outside these planes for the common pairs. Use $s-\ell$ further coordinates outside the planes for the remaining first pairs. For the $s'-\ell$ remaining second pairs use first up to $2d$ coordinates on the additional planes, then reuse as many of the $s-\ell$ coordinates as possible, then use fresh ones. The inequalities $2r+s,2r'+s'\le\dim K$ ensure enough coordinates.

In the difference, the common pairs cancel. Eliminating the $d$ planes costs rank $2d$ and introduces only wedges of second pairing functionals. The remaining rectangular pairing has rank $u=\max(s-\ell,s'-\ell-2d)$, by independence of the $2$ residual lists. The $2$ shears together allow every correction vanishing on $T_\rho\times T_\rho$, including cancellation of the wedges just introduced. Choose the remaining quotient form to be the pullback of its restriction there by a projection onto $T_\rho$. Its rank is $2c$. The resulting rank is therefore bounded above by
$$2(d+u+c)=2\big(\max\{r-r'+s,r'-r+s'\}+c-\ell\big)$$
using $d=r-r'$ and the formula for $u$. This gives the asserted upper bound by Proposition~\ref{rmetric}, using the inverse alignment after reversing the products if $r<r'$.

\emph{Removing the nuclear matrices.} Write $O$ for the tensor power of the complexified octonions. In the coordinates just chosen, the subalgebra on $L$ is $O^p$, for a bilinear sign cocycle $p$ of commutation form $B$, after a diagonal unitary change. Use $O^q$ and $B'$ on the other side. In this argument the $2$ sets of coordinates may be chosen independently before the alignment. Use the normal form of Section~9, so the copy of $M_a$, $a=2^r$, with the same matrix at every nuclear vertex, commutes with each $z_u$, $u\in L$.

For a size-$m$ solution project its map $\Phi$ to a single target component $J$. Represent that component, including the coefficients, inside
$$M_{2^{s'}a'm}\otimes O^q,\qquad a'=2^{r'}$$
where a nuclear element is block diagonal over $j\in J$, and $z'_v$ acts as the permutation $j\to j+C'(-,v)|_{H'}$ tensored with the grade-$v$ basis vector of $O^q$. Indeed these permutations multiply additively and implement exactly the commutation with nuclear elements. The images of the products of nuclear blocks and $z'_v$ are linearly independent for distinct matrix units and grades. This gives an injective unital model preserving the involution $e_x^*=(-1)^{f(x,x)}e_x$. That involution reverses products by polarization. The cap identity of Section~1 shows that $\Phi$ also preserves it.

The image of the constant $M_a$ is a unital matrix subalgebra in grade zero. By a unitary basis change inside each target vertex it acts as $M_a\otimes1$. Taking the commutant strips off this matrix factor. Consequently the images of $z_u$ have the form
$$1_a\otimes\sum_{v\in L} V_{vu}\otimes e'_v, \qquad V_{vu}\in M_n,\quad n=2^{s'+r'-r}m$$
where $n$ is the remaining matrix size. The resulting map $O^p\to M_n\otimes O^q$ is multiplicative and unital. The matrix $V$ is also unitary. Indeed the projection onto the nucleus is intertwined by the top-eigenspace argument of Section 9, valid for all block counts, so every nonzero source quotient grade has zero target grade-zero coefficient, even after projecting to $J$. Taking grade zero of the image of $z_u^*z_w$ gives $\sum_v V_{vu}^* V_{vw}=\delta_{uw}1_n$. The square matrix is finite.

\emph{Keeping the $2$ families of signs.} For each basis functional $\alpha\in U_0$ choose a lift $z\in H$. After removing $M_a$, the corresponding nuclear group unit gives a self-adjoint involution $P_\alpha$ in $M_n$. Likewise the target units from $H'$ give involutions $Q_\gamma$ for a basis of $U'_0$. Their actions are
$$P_\alpha V_{vu} P_\alpha=(-1)^{\alpha(u)} V_{vu},\qquad Q_\gamma V_{vu}Q_\gamma=(-1)^{\gamma(v)}V_{vu}$$
on the source and target indices respectively. All these involutions commute. Indeed the source units land in block diagonal nuclear matrices and the target units are scalars on each vertex. Both families commute with the removed matrix factor.

\emph{Undoing the twists.} We give the support argument explicitly. With the regular matrices of Proposition~\ref{rmodel}, the entries
$$X_{vu}=V_{vu}\otimes\lambda_v^q\otimes\lambda_u^{\bar p}$$
form a unitary matrix preserving the untwisted product of $O$. We show first that these entries are commuting self-adjoint matrices, and that every simultaneous eigenvalue matrix acts by a factor permutation and independent factor automorphisms.

For a single block the imaginary cross product gives the classical trivalent tensor in the $G_2$ diagram calculus of Kuperberg~\cite{Kup}. We need to distinguish contractions within one block from products involving different blocks.

On $O$ write $D_k$ for the space of grades having exactly $k$ nonzero blocks, and $P_k$ for its orthogonal projection, zero for $k>b$. The overlap of the $2$ bracketings from Section~9 has eigenvalue $64^b4^{-k}$ on $D_k$, since each nonzero block has contraction rank $2$. Thus $X$ commutes with all $P_k$ and fixes the unit. Write $W=D_1=\bigoplus_i W_i$ with $W_i$ the imaginary space in the $i$-th factor. On $W$ the negative scalar part of the product is the ordinary bilinear dot product $\langle\, ,\,\rangle$. Preservation of this pairing and unitarity make the entries of $X|_W$ self-adjoint. The maps
$$\beta=P_1m_O|_{W\otimes W},\qquad \gamma=P_2m_O|_{W\otimes W}$$
intertwine the corresponding ordered tensor powers, where $m_O$ is multiplication. Intertwiners are closed under ordered tensor products, compositions and adjoints, the last because the matrices are unitary.

Let $F$ exchange the $2$ factors of $W\otimes W$, and let $E$ project onto $\bigoplus_i W_i\otimes W_i$. To recover them without assuming commutation, put
$$H(x,y,z,w)=\langle\beta(x,y),\beta(z,w)\rangle,\qquad J_0(x,y,z,w)=H(x,y,z,w)+H(y,z,w,x)$$
for $x,y,z,w\in W$. Cyclic rotation here is an ordered operation. Append the dot-product cup, apply $H$ to the middle $4$ legs and pair the outer legs. Likewise, appending $2$ nested cups and applying $J_0$ to the first $4$ legs gives an intertwiner $S$ with
$$\langle S(x\otimes y),w\otimes z\rangle=J_0(x,y,z,w)$$
where the order of $w,z$ in the pairing comes from the nested cups. The right-hand side vanishes on vectors from individual blocks unless all 4 lie in one block. There $\beta$ is the imaginary cross product, with
$$\langle\beta(x,y),\beta(x,y)\rangle=\langle x,x\rangle\langle y,y\rangle-\langle x,y\rangle^2$$
by the octonion norm identity, as in Baez~\cite{Baez}. Indeed left multiplication by imaginary basis units gives skew orthogonal matrices squaring to $-1$ and anticommuting in distinct grades. The last identity follows by exchanging the first $2$ units in a triple, since the determinant is symmetric in characteristic $2$ and the units anticommute. Consequently $L_x^t L_x=\langle x,x\rangle 1$, giving the formula after removing the scalar part. The difference
$$H(x,y,z,w)-\langle x,z\rangle\langle y,w\rangle+\langle x,w\rangle\langle y,z\rangle$$
is alternating. Indeed it is skew in each pair and symmetric under pair exchange, and successive polarization of its vanishing at $(x,y,x,y)$ gives vanishing at $(x,y,x,w)$ and antisymmetry in slots $1,3$. Its cyclic rotations therefore cancel in $J_0$. It follows that on each $W_i\otimes W_i$ the operator $S$ is $2F-1$ minus the dot-product cap followed by its cup. Its eigenvalues are $1,-3,-6$ on symmetric traceless, alternating and scalar tensors, respectively, and it is zero on mixed summands.

Hence the operators
$$E=1-\mathbf1_{\{0\}}(S),\qquad FE=E-2\mathbf1_{\{-3\}}(S)$$
are polynomials in $S$. On the other hand $\gamma^*\gamma=(1-E)(1+F)$, since the $2$ orders of distinct factors map isometrically onto the same output by multiplication. Thus
$$F=FE+\gamma^*\gamma-(1-E)$$
is an intertwiner. Comparing its entries shows that all coefficients on $W$ commute.

Every basis vector is an ordered product of single-block basis vectors in distinct factors, so all entries of $X$ are real polynomials in these commuting self-adjoint entries. In a simultaneous eigenvalue matrix $g$, preservation of $E$ preserves the condition $E(x\otimes x)=x\otimes x$, which singles out the union of the $W_i$. A linear subspace in this union lies in a single block, as seen by adding vectors in different blocks. Thus $g$ permutes the blocks, and the product then gives its tensor decomposition.

\emph{Recovering an alignment on each spectral space.} Partition the finite set of simultaneous eigenvalue matrices into orbits under left and right diagonal grading characters. This set is stable because diagonal characters on the regular factors conjugate the corresponding regular matrices by their grading signs. Each orbit projection is a polynomial in the $X_{vu}$ of total row and column degrees zero, by interpolation on the finite set and averaging over the characters. Each such monomial is a scalar times the corresponding product of $V_{vu}$ tensored with the auxiliary identity. The projections therefore have the form $D\otimes1\otimes1$. They commute with the $X_{vu}$, so $D$ commutes with every $V_{vu}$. The zero degrees ensure commutation also with both families of signs.

On one such nonzero subspace fix a representative $g$. If $g_{vu}\ne0$, then $X_{vu}^*X_{vu}=|g_{vu}|^2$ on the orbit space. Consequently $V_{vu}/|g_{vu}|$ restricts to a unitary on $D\mathbb C^n$. Products with the same total bidegree are proportional there. Indeed their $X$ products have proportional nonzero values throughout the orbit, and the regular products agree up to phases.

Commutativity of $X$ gives
$$V_{vu}V_{v'u'}=(-1)^{B'(v,v')+B(u,u')}V_{v'u'}V_{vu}$$
on this subspace. Thus we obtain projective unitaries for the span $H_g\subset L\oplus L$ of all supported pairs, still conjugated by the $2$ families with the prescribed signs.

Undo the block permutation of $g$. Since the entry at $(0,0)$ is one on each factor, $H_g$ is then the direct sum of the single-block support spans. Each such span projects onto both copies of $\mathbb F_2^3$ by invertibility. It therefore contains the graph of an invertible map. Indeed it induces an isomorphism of the $2$ quotients by the subspaces paired with zero. Lift this isomorphism on complementary spaces and match the equal-dimensional kernels arbitrarily. Restoring the permutation gives a graph $\{(\rho u,u):u\in L\}$ in $H_g$ with $\rho\in\mathcal P$. Its unitaries together with the $2$ commuting families form a projective unitary representation on this spectral space of $L\oplus U_0\oplus U'_0$. Its commutation form, evaluated on $(u,\alpha,\gamma)$ and $(w,\lambda,\nu)$, is
$$(B+\rho^*B')(u,w) +\alpha(w)+\lambda(u)+\gamma(\rho w)+\nu(\rho u)$$
by multiplying the commutation signs. Its rank is $2(s+s'-\ell_\rho+c_\rho)$. Indeed the cross pairing has rank $s+s'-\ell_\rho$ and kernel $T_\rho$ on $L$. Splitting off the corresponding hyperbolic planes leaves the restriction to this kernel and zero directions. Thus the dimension of this spectral space is divisible by $2^{s+s'-\ell_\rho+c_\rho}$. For the role of alternating bicharacters in projective representations of finite abelian groups, see Zhmud'~\cite{Zh}. Here, in symplectic coordinates the first members of the pairs, rephased to involutions, have joint eigenspaces permuted transitively by the second members. This argument requires no faithfulness.

Summing over the spectral spaces gives
$$2^{s+s'+\min_\rho(c_\rho-\ell_\rho)}\mid n$$
for the reduced matrix size $n$. Since $n=2^{s'+r'-r}m$, and reversal gives the same minimum with $\rho$ replaced by $\rho^{-1}$, the $2$ bounds yield $2^e\mid m$. The alignment attains $2^e$, and direct sums give all multiples. Every other linear alignment gives a solution by the Pauli construction, which proves the rank equality too.
\end{proof}

For a single volume we can now compute the whole set of sizes by evaluating the graph of Section 4 once on each algebra.

\begin{samepage}
\begin{corollary}
Suppose both inputs have grade dimension $n$ and their associator radicals have codimension $3$. The pair $Z_f(D_{10}),Z_{f'}(D_{10})$ determines the entire set
$$\mathcal S(E_f,E_{f'})=2^{\Delta+\eta}\mathbb N_{>0}$$
of coefficient sizes between their odd algebras, with $\Delta,\eta$ as in Section 7.
\end{corollary}
\end{samepage}

\begin{proof}
Put $N=2^n$. The cycle rank of $D_{10}$ is $6$, so $W_f(D_{10})=2^{-5}Z_f(D_{10})-N^6$. By Proposition~\ref{prop:torus-ten} the odd part of $512W_f(D_{10})/N^5$ identifies a row of Lemma~\ref{lem:radical-orbits}. In their displayed order the pairs $(s,t)$ are
$$(0,0),\quad (0,1),\quad (1,1),\quad (1,0),\quad (2,0),\quad (3,0)$$
because at $s=1$ the octonion commutation exponent restricts to the nonzero alternating form on $L_0$. Thus the zero restriction of $C$ corresponds to $t=1$ in this case. Dividing by the coefficient of the row recovers $2^h$ and hence $r=(n-3-h)/2$. The same calculation gives $r',s',t'$. Theorems~\ref{ra:minimum} and~\ref{ra:spectrum} give the result.
\end{proof}

For example, take $n=5$ and the normal forms in the example of Section 8. For $(1,0,0)$ the normalized value $512W_f(D_{10})/N^5$ is $232$. The values for $(0,1,1)$ and $(0,1,0)$ are $640$ and $544$, respectively. Thus the first comparison gives all multiples of $4$, and the second gives all multiples of $2$.

For arbitrary products one can still use the additivity of the possible sizes.

Fix $2$ products admitting a finite matrix solution. Let $\mathcal S$ be the set of all positive coefficient sizes and put $\delta=\min\mathcal S$. A direct sum of solutions is a solution, since the $2$ ordered coefficient multiplications are block diagonal. Thus $\mathcal S$ is closed under addition.

\begin{samepage}
\begin{proposition}
Write $a=\gcd\mathcal S$. For some integer $n_0\ge1$ we have
$$\{an:n\ge n_0\}\subseteq\mathcal S\subseteq a\mathbb N_{>0}$$
with $n$ ranging over integers. For a sum of volume forms, $a=\delta$ and we may take $n_0=1$.
\end{proposition}
\end{samepage}

\begin{proof}
The residues of $\mathcal S$ modulo $\delta$ form a nonempty additive subsemigroup of a finite cyclic group and hence a subgroup. They are exactly the multiples of $a$ modulo $\delta$, by the definition of the greatest common divisor. For each attained residue $j$, let $m_j$ be its least positive representative in $\mathcal S$. Adding copies of $\delta$ gives
$$m_j+\delta\mathbb Z_{\ge0}\subset\mathcal S$$
and therefore every multiple of $a$ above $\max_j m_j$ occurs. The last assertion follows from Theorem~\ref{ra:spectrum}.
\end{proof}

The program \texttt{signed\_sizes.py} compares the augmented rank with the single-volume formula over the dimensions listed in Section 9.

\section{Irreducible matrix sizes}

Taking direct sums gives every multiple of the minimum and leaves the coefficient matrices block diagonal. When can the entries of the solution generate $M_m$ as a $C^*$-algebra? We call such a solution irreducible. If both products have a common associative tensor factor, one can act independently on matrix units or on central summands. We need a construction that still works when the nuclear matrix sizes differ and the nuclear grades interact with the quotient.

\begin{samepage}
\begin{theorem}\label{irred}
Let $A\ne0$ be an alternating trilinear associator with $K=\operatorname{rad}A\ne0$. For any $2$ twists with associator $A$ and any $\sigma\in\operatorname{Stab}(A)$ put
$$a=2^{\frac12\operatorname{rank}(C+\sigma^* C')}$$
Every positive multiple of $a$ occurs irreducibly. In particular for the sums of volume forms of Theorem~\ref{ra:spectrum} the irreducible sizes are exactly $2^e\mathbb N_{>0}$.
\end{theorem}
\end{samepage}

\begin{proof}
The Pauli construction of Proposition~\ref{rmetric} gives $e_x\to e'_y\otimes T_x$ with $y=\sigma x$. The $T_x$ generate $M_a$, since the symplectic basis gives all Pauli generators up to phases. Fix a multiplicity $l$. We will attach matrices on $\mathbb C^l$ to this solution.

Rephase a target unit of grade $0\ne z\in K$ to a self-adjoint involution $u$. Its spectral projections in the nucleus and their commutation rule are
$$p_i=\frac{1+(-1)^iu}{2},\qquad e'_y p_i=p_{i+\tau(y)}e'_y,\qquad \tau(y)=C'(z,y)$$
where $i$ is binary and $\tau$ is linear. Consider maps of the form
$$\Phi(e_x)=\sum_{i=0}^1 p_i e'_y\otimes T_x\otimes D_i(y)$$
for unitaries $D_i(y)$ with $D_i(0)=I$. By nuclearity, multiplicativity follows exactly from
$$D_i(y+w)=D_i(y)D_{i+\tau(y)}(w)$$
for all $i,y,w$. For unitarity suppose $D_i(y+z)=D_i(y)$. The vectors $p_0e'_y,p_1e'_y$ are orthogonal with squared norms $1/2$, so each column has norm one. Distinct columns overlap only for grades $y,y+z$. Since $D_i(y)^*D_i(y+z)=I$, their inner product has the scalar factor
$$\sum_{i=0}^1\langle p_i e'_y,p_i e'_{y+z}\rangle=\langle e'_y,e'_{y+z}\rangle=0$$
by orthogonality of the projections and $p_0+p_1=1$. We can also extract both $T_x\otimes D_i(y)$ by linear combinations of entries in the column.

\emph{Central case.} Since $A$ induces a nonzero alternating trilinear form on $V/K$, we have $\dim(V/K)\ge3$. For $\tau=0$ take independent linear forms $\alpha,\beta$ on $V/K$. On indices $j\in\mathbb Z_l$ let $P,Q$ implement the permutations $j\to-j$, $j\to1-j$ respectively, and put $R=I-2E_{00}$. Set
$$D_0(y)=P^{\alpha(y)}R^{\beta(y)},\qquad D_1(y)=Q^{\alpha(y)}$$
which works since $P$ fixes zero and commutes with $R$. Multiplying one extracted coefficient by the adjoint of the other gives $I\otimes QP$ and $I\otimes R$ for bit pairs $(1,0),(0,1)$ respectively. The cyclic shift and $E_{00}$ generate all matrix units.

\emph{Noncentral case.} For $\tau\ne0$ choose a linear form $\alpha$ on $V/K$ independent of $\tau$ after pullback. Take $W_0=I$, $W_1=W$ diagonal unitary with pairwise distinct squared entries. Let $P$ be a self-adjoint unitary with no zero entries, for instance $I-2vv^*$ with $v$ a unit vector having all coordinates different from zero and no squared modulus $1/2$. Put
$$D_i(y)=W_i P^{\alpha(y)}W_{i+\tau(y)}^*$$
so the intermediate factors cancel and both conditions hold. For $(\tau(y),\alpha(y))=(1,0)$ the last factors are $W^*,W$. Thus we recover $I\otimes W^2$, hence all $I\otimes E_{jj}$. For $(0,1)$ we extract $T_x\otimes P$. Compressing to the diagonal entries, dividing by $P_{jj}$ and summing gives $T_x\otimes I$. We recover $I\otimes P$, and its entries between the diagonal projections give every matrix unit.

In both cases we have $I\otimes M_l$. Removing the last factors now gives all $T_x\otimes I$, hence the whole $M_{al}$. For a sum of volumes choose a minimizing $\sigma$ and apply the divisibility of Theorem~\ref{ra:spectrum}.
\end{proof}

The program \texttt{irreducible.py} checks both constructions on a $4$-dimensional grade space. Take any nonassociative binary cubic product with nonzero associator radical and compare it with itself. We obtain irreducible solutions in every positive size, by taking $\sigma=1$. In particular the ordinary flip cannot be built from its multiplication by ordered tensor products, compositions and adjoints. Such a flip would commute with the ordered tensor square of every solution, forcing all entries to commute.

\begin{samepage}
\begin{proposition}\label{finite}
For the products of Theorem~\ref{ra:spectrum} with $K=0$, every irreducible size $m$ satisfies
$$m=2^j,\qquad e\le j\le \frac{\operatorname{rank} B+\operatorname{rank} B'}2$$
so even one radical direction changes the boundedness of the irreducible sizes.
\end{proposition}
\end{samepage}

\begin{proof}
In the proof of Theorem~\ref{ra:spectrum} the matrix $V$ is now the original solution in the chosen bases. The orbit projections commute with its entries, so irreducibility leaves just one orbit. The supported entries are scalar multiples of projective unitaries for $H_g$, with commutation form $(B'\oplus B)|_{H_g}$. Unitaries in the radical of this form act by scalars. A symplectic basis of the quotient gives $j$ commuting pairs of Pauli generators, with anticommutation within each pair. They generate $M_{2^j}$, where $2j$ is the rank of the restriction. This proves the upper bound. The lower bound follows from divisibility.
\end{proof}

\section{Computational checks}

The programs are available on the authors' GitHub pages. With Python 3.11, NumPy and assertions enabled, run \texttt{python3 -B check.py} from the folder containing the programs. Use one BLAS thread and compare the output with \texttt{verified.txt}. The default run uses the CPU and the recorded GPU results. With CuPy and a compatible NVIDIA device, the option \texttt{-{}-cuda} repeats the GPU calculation.

The script \texttt{graph\_tests.py} checks the short tests without enumerating ribbon graphs. For $q=5$ in genus one it forms the $10$ determinant bits on the $8^3$ assignments of $z,u,v$ for each of the $5$ pairs in the torus calculation. The binary Walsh transform of the frequencies sums the signs of all $1024$ formal corrections. The $7$ triples of averages in Section~\ref{sec:small} have multiplicities
$$1,\quad7,\quad84,\quad84,\quad336,\quad64,\quad448$$
in table order. In genus $2$ the formal corrections for $q=4,5$ give $2,9$ evaluation vectors respectively. The formal lists give upper bounds on the possibilities for graphs.

For the genus-$2$ graph with $10$ vertices the program checks the faces and all $8^6$ quotient flows. It verifies the costs through $n=9$, the examples of the single tests through $g=16$, the relations and dimensions through degree $8$, the ranks by face count through genus $6$ and the Pauli solution at $n=7$. The record is \texttt{graph\_tests.txt}.

The program \texttt{irreducible.py} tests Section 11 over the field of order $1009$. Use the determinant on the first $3$ bits. Add either zero or $x_4 y_1$ to the target factor, then optionally add $x_1 y_2$ for the source. For each of these $4$ comparisons and $1\le l\le5$ the program checks the products, the unitary identities and the dimension of the generated algebra. It evaluates Gaussian rationals at the $2$ opposite square roots of $-1$ for the adjoint check. The record is \texttt{irreducible.txt}.

The program \texttt{torus10.py} checks the graph, the phase expansion and all $8^6$ quotient flows. Independently, \texttt{cpu1.py} and \texttt{gpu.py} compute the total of the row sums and the sum of their fourth powers for $P=x_1x_2x_3+Q$ over all homogeneous square-free quadratic $Q$ in dimensions $3$ through $6$. They give the counts
$$
\begin{array}{|l|rrrr|}\hline
n&3&4&5&6\\
 \text{Refinements}&8&64&1024&32768\\
 \text{Distinct pairs of traces}&2&4&7&10\\ \hline
\end{array}
$$
in agreement with Corollary~\ref{cor:counts}.

The recorded GPU computation used a GeForce RTX 3050. In dimension $3$ the spherical prisms of lengths $3$ and $5$ gave $1408$ and $47104$ for $W_f$ on all $8$ choices. The arithmetic checks of the class counts are in \texttt{counts.py}.

The CPU script \texttt{distance.py} generates every decomposable nonzero wedge once by taking the $2$ smallest nonzero vectors of its plane in the dual, then uses breadth-first search in the orbit graph. Independently \texttt{cuda\_distance.py} uses one CUDA thread per alternating form, binary elimination and integer minimum reductions against all canonical representatives. The 2 computations agree on all $594$ ordered pairs after enumerating $270566472$ forms on a GeForce RTX 3050. These computations verify the rank optimization. The lower bound for arbitrary operator coefficients is analytic.

The separate check \texttt{python3 -B signed\_sizes.py} evaluates the commutation matrices on all $168$ graphs of $\mathrm{GL}(3,2)$ for the one-volume normal forms. The resulting exponents agree with $\Delta+\eta$ for the same $594$ ordered pairs. This checks the specialization of Theorem~\ref{ra:spectrum}.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}